\documentclass[11pt,letterpaper]{amsart}

\usepackage[textwidth=463pt,textheight=660pt,left=77bp,top=85.2bp]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{url}
\definecolor{adblue}{rgb}{0,0,0.7}
\definecolor{adpurple}{rgb}{0.36,0,0.36}
\usepackage[colorlinks=true,linkcolor=adblue,citecolor=adblue,
 urlcolor=adpurple]{hyperref}
\hypersetup{pdftitle={Differential transcendence of cubic and quartic polynomial series},
 pdfauthor={Igor Pak},pdfsubject={Cubic and quartic polynomial series, Jacobi version 2}}

\numberwithin{equation}{section}
\newtheoremstyle{adplain}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\itshape}{}{\bfseries}{.}{.5em}
 {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{(\textcolor{adblue}{#3})}}}
\theoremstyle{adplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheoremstyle{adremark}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\normalfont\small}{}{\small\bfseries}{.}{.5em}
 {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{(\textcolor{adblue}{#3})}}}
\theoremstyle{adremark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\,d}
\newcommand{\Lap}{\mathcal L}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\supp}{\operatorname{supp}}

\renewcommand{\S}{\ensuremath{\mathsection}}
\title[Cubic and quartic polynomial series]{Differential transcendence of cubic and \\ quartic polynomial series}
\author{Igor Pak}
\date{\today}
\begin{document}
\begin{abstract}
We prove that the characteristic generating function of the values of
any integer-valued quartic polynomial with positive leading coefficient
satisfies no algebraic differential equation, even after restricting
its nonnegative integer inputs to a nonempty union of residue classes.
In particular, this proves the fourth-power case of the conjecture of
Chowla and Chowla. The proof extends Helminen's theorem for the
cubic series $H(q)=\sum_{n\ge0}q^{n^3}$. We give a self-contained
exposition of his argument and establish the additional analytic
estimates required for quartics. Exact Fourier decompositions separate
exponential contributions whose arithmetic labels lead to an
invertible Vandermonde matrix.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Main results}
A formal power series $F\in\C[[q]]$
is called \emph{differentially algebraic} if it
satisfies an \emph{algebraic differential equation}
(ADE) of the form $Q(q,F,F',\ldots,F^{(k)})=0$ for some $k\ge0$
and some nonzero polynomial $Q\in\C[q,X_0,\ldots,X_k]$.
Derivatives are taken term by term.
Otherwise, $F$ is called \emph{differentially transcendental}.
Equivalently, the family $q,F,F',F'',\ldots$ is
algebraically independent over $\C$ in $\C[[q]]$.

Consider the following four generating functions, which
exhibit different behavior:
\[\sum_{n\ge0}q^n\ = \ \frac{1}{1-q}\,,\quad \sum_{n\ge0}\, q^{n^2}\,, \quad
 H(q) \, := \, \sum_{n\ge0}\, q^{n^3}\quad\text{and}\qquad
 L(q) \, := \, \sum_{n\ge0}\, q^{n^4}.
\]
Here the first is rational, while the second satisfies an ADE by Jacobi's
classical work~\cite{Jacobi}. The corresponding question for the last
two series remained open until now.

\begin{theorem}[Helminen~\cite{Repo}]\label{thm:main}
The series $H(q)$ is differentially transcendental over $\C(q)$.
\end{theorem}

\begin{theorem}\label{thm:quartic-main}
The series $L(q)$ is differentially transcendental over $\C(q)$.
\end{theorem}

In Theorem~\ref{thm:quartic}, we extend the
quartic theorem to allow lower-degree terms, rational
coefficients giving integer values, and periodic restrictions on the
input indices.

We present Helminen's cubic proof in detail and extend its method to
quartics. The argument rewrites each generating function as a sum of
exponential contributions and distinguishes their products by
arithmetic properties of the exponents. Exact integral formulas are
needed because the contributions that obstruct an ADE can be
exponentially small.  See also \S\ref{rem:prime-exponents} for further
work on the subject.

\subsection{Background}
Chowla and Chowla~\cite{ChowlaChowla} conjectured in 1984 that
$\sum_{n\ge1}q^{n^d}$ satisfies no ADE for every integer $d>2$.
Lipshitz and Rubel later recorded the cubic case
explicitly~\cite[p.~212]{LR91}; it appears as Conjecture~2.6
in~\cite{Pak}. Their earlier gap theorem~\cite{LR86} proves
differential transcendence for a power series with infinitely many
nonzero coefficients and \emph{Hadamard gaps}: its successive
nonzero exponents $m_j$ satisfy $m_{j+1}/m_j\ge1+\delta$ for some
$\delta>0$. This criterion does not apply to cubes or fourth powers,
since $(n+1)^d/n^d\to1$. Rubel's survey~\cite{Rubel} gives broader
historical background.

Costin and Huang~\cite[Thm.~4]{CH09} obtained analytic expansions near
the circle of convergence for series with power exponents, including
the exponential scales proportional to $n^{3/2}$ for cubes.
Helminen~\cite{Repo} uses these scales to exclude differential
relations. His release contains two proofs, one using analytic
continuation and one on the positive real ray formalized in Lean.
We develop the second argument here. The separate prime-counting result~\cite{HelminenPrimes}
resolves the corresponding part of Conjecture~2.5 in~\cite{Pak}.

The linear case is much easier. A series $F\in\C[[q]]$ is called
\emph{D-finite} if
\[
 \sum_{j=0}^r a_j(q)F^{(j)}(q)=0
 \quad\text{for some}\quad a_j\in\C[q],
\]
where not all $a_j$ are zero. The square, cubic, and quartic series
above have radius of convergence one and gaps between successive
nonzero exponents tending to infinity. Fabry's gap theorem therefore
makes the unit circle a \emph{natural boundary}, meaning that analytic
continuation is impossible across any point of that circle
\cite[p.~382]{Fabry}.
Now, a D-finite function analytic at the origin has
only finitely many finite singularities
\cite[Thm.~1]{FGS}, so these series are not D-finite.

Similarly, recall that the coefficient sequences of D-finite
series are \emph{P-recursive}, i.e.\ satisfy the
fixed-order linear recurrences with polynomial coefficients
\cite[Ch.~6]{Stanley}.
Now, beyond the finitely many zeros of the leading
recurrence coefficient, a sufficiently long block of zeros forces
all later coefficients to vanish. This excludes a linear equation
but is compatible with Jacobi's ADE for the theta function.

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for mild editing by the author (mostly restricted to Introduction
and References),
this paper is fully written by ChatGPT-6 Pro in response to a single
prompt.  The author made no mathematical contribution to the paper,
made no effort to check the validity of the results, and takes
no credit for obtaining them.  The goal was to clarify Helminen's
AI assisted cubic proof in \cite{Repo} and check whether this
approach can be
generalized to higher degrees.
}

\section{Definitions and notation}
We write $\N=\{0,1,2,\ldots\}$. The ring $\C[[q]]$ consists of formal
series $F=\sum_{m\ge0}f_mq^m$. Write $[q^m]F=f_m$ for coefficient
extraction. Addition is coefficientwise, and multiplication is the
\emph{Cauchy product}:
$[q^m](FG)=\sum_{i=0}^m f_i g_{m-i}$ for
$G=\sum_{m\ge0}g_mq^m$. The formal derivative is
\[
 \partial_q F=\sum_{m\ge0}(m+1)f_{m+1}q^m,
 \qquad F^{(j)}=\partial_q^jF,\quad F^{(0)}=F.
\]
The field $\C((q))$ of formal Laurent series allows finitely many
negative powers and contains the rational function field $\C(q)$.
Thus differential algebraicity is equivalent to the existence of a nonzero
$R\in\C(q)[X_0,\ldots,X_r]$ with
$R(F,F',\ldots,F^{(r)})=0$ in $\C((q))$: multiplying by a common
nonzero denominator gives an ADE with polynomial coefficients.

An indexed family $(f_i)_{i\in I}$ in a commutative $\C$-algebra is
\emph{algebraically independent over $\C$} if no nonzero polynomial
over $\C$ in finitely many entries with distinct indices evaluates
to zero.

The total degree of a nonzero polynomial is the largest sum of the
exponents in a monomial with nonzero coefficient.
Complex fractional powers use the principal logarithm, on
$\C\setminus(-\infty,0]$. Real powers $p^s$ use $p>0$.
The relations $f(p)=O(p^s)$ and $f(p)=o(p^s)$ are understood as
$p\to+\infty$; the first means $|f(p)|\le Cp^s$ for all sufficiently large $p$, and
the second means $f(p)/p^s\to0$.
We say a series of holomorphic functions converges \emph{normally} if
it converges absolutely and uniformly on each compact subset of its
domain. Constants in estimates may depend on a fixed derivative order,
but not on a varying mode index.

For a set $S\subseteq\N$, its \emph{characteristic generating function}
is $F_S(q)=\sum_{m\in S}q^m$: each value has coefficient one,
regardless of how many descriptions it has.
A polynomial $P\in\Q[x]$ is \emph{integer-valued on $\N$} if
$P(n)\in\Z$ for every $n\in\N$. Equivalently, it is an integer
linear combination of the \emph{binomial polynomials} $\binom{x}{i}$;
see, e.g.,~\cite{Nagell,Polya}.

Given an integer $M\ge1$ and a nonempty set
$R\subseteq\{0,\ldots,M-1\}$, define
\[
 S_{P,R}=\{P(n):n\in\N,\ n\bmod M\in R,\ P(n)\ge0\}.
\]
Thus the restriction is periodic in the input index; the values
of $P$ need not form a periodic set.

\begin{theorem}\label{thm:quartic}
Let $P\in\Q[x]$ be integer-valued on $\N$, have degree four,
and have positive leading coefficient. For every $M$ and $R$ as
above, the characteristic generating function $F_{S_{P,R}}$ is
differentially transcendental over $\C(q)$.
\end{theorem}

Theorem~\ref{thm:quartic} is proved in \S\ref{sec:quartic}.
Its applications include fourth powers in an arithmetic progression,
the values $n^4+n^2$, and the binomial values $\binom n4$.
Repeated values and finitely many negative values cause no difficulty:
the characteristic series counts each nonnegative value once.

\section{From a formal equation to an autonomous equation}
\label{sec:transfer}

We first justify analytic evaluation. We then show that a putative
formal equation places the function $Y$, defined below, in a finite
polynomial differential system. A dimension argument produces an autonomous equation for $Y$.
This reduction is independent of the Fourier analysis that follows.

\subsection{The analytic statement}
For $s>0$ let $\Gamma(s)=\int_0^\infty e^{-u}u^{s-1}\dd u$.
For $p>0$, let
\begin{equation}\label{eq:Y}
 q(p)\ := \ e^{-1/p^2}\,,\qquad
 Y(p) \ := \ H(q(p))\, - \, \frac12 \, - \, \Gamma(4/3) \thinspace p^{2/3}.
\end{equation}
These functions are real analytic on $(0,\infty)$, that is,
locally given by convergent power series in $p$ with complex
coefficients.

From now on, $Y^{(j)}$ and derivatives of other functions of $p$
mean $d^j/dp^j$, while derivatives of $H$ mean $\partial_q^jH$.
A \emph{tail} is an interval $(p_0,\infty)$ with $p_0>0$.
An \emph{autonomous polynomial differential relation} has constant
complex coefficients and no explicit occurrence of the variable.

\begin{theorem}\label{thm:physical}
For every integer $J\ge1$ and every $P\in\C[X_0,\ldots,X_{J-1}]$,
if $P(Y,Y',\ldots,Y^{(J-1)})=0$ on a tail, then $P=0$.
\end{theorem}

The rest of this section reduces Theorem~\ref{thm:main} to this
statement. Sections~\ref{sec:exact-waves}--\ref{sec:laplace-algebra}
then give an exact decomposition of $Y$ into a background and terms
with exponential factors $e^{-an^{3/2}p}$ and
$e^{-\overline a n^{3/2}p}$, where $a$ is a fixed nonreal number
with $\Rea a>0$.
We call the constant $\lambda$ in $e^{-\lambda p}$ its
\emph{exponential rate}. Section~\ref{sec:separation} proves that
each distinct rate in a polynomial identity has zero coefficient.
Writing $n=dk^2$, where no prime square divides $d$, assigns formal
variables to these factors without losing their multiplicative
relations. Sections~\ref{sec:marks}--\ref{sec:jacobian} finish the
proof with an invertible matrix of partial derivatives evaluated
at distinct prime indices. Section~\ref{sec:quartic} supplies the
new analytic and arithmetic steps for quartic polynomials.

\subsection{Evaluation of the formal series}
For a condition $E$, write $\mathbf1_E=1$ if $E$ holds and
$\mathbf1_E=0$ otherwise. For $j,m\ge0$, formal differentiation gives
\begin{equation}\label{eq:coefficient-bound}
 [q^m]H^{(j)}=
 \frac{(m+j)!}{m!}\,\mathbf1_{\{m+j\text{ is a cube in }\N\}},
 \qquad
 \bigl|[q^m]H^{(j)}\bigr|\le j!(m+1)^j.
\end{equation}
The inequality follows from $m+i\le i(m+1)$ for $1\le i\le j$;
for $j=0$ it is immediate.

\begin{lemma}\label{lem:evaluation}
Every formal derivative $H^{(j)}$ converges absolutely and locally
uniformly in $|q|<1$. It is the corresponding analytic derivative of
$H$. Every polynomial identity among $q,H,H',\ldots$ in $\C[[q]]$
therefore holds at every $q\in\C$ with $|q|<1$.
\end{lemma}

\begin{proof}
For $0<r<1$, the series $\sum_{m\ge0}(m+1)^j r^m$ converges.
Equation~\eqref{eq:coefficient-bound} gives uniform convergence on
$|q|\le r$ for every fixed derivative order. The usual power-series
differentiation theorem applies. Absolute convergence also justifies
each finite Cauchy product, so formal polynomial evaluation agrees with
analytic evaluation. A formal zero series has zero analytic sum.
\end{proof}

In particular, the composition with $q(p)$ in~\eqref{eq:Y} is
real analytic. To see this without a boundary argument, fix $p_0>0$.
The map $p\mapsto e^{-1/p^2}$ has a holomorphic extension to a small
complex disk about $p_0$ whose image lies in $|q|<1$. The same applies
to the chosen branch of $p^{2/3}$ near $p_0$.

\subsection{Polynomial differential systems}
Let $I$ be an open real interval. A \emph{polynomial differential system}
on $I$ is a smooth map $u=(u_1,\ldots,u_N):I\to\C^N$ satisfying
$u_i'=\Phi_i(u)$, where each $\Phi_i\in\C[U_1,\ldots,U_N]$.
For any polynomial $g$ in the $U_i$, the chain rule gives
\[
 \frac{d}{dp}g(u(p))=(\mathcal Dg)(u(p)),\qquad
 \mathcal Dg=\sum_{i=1}^N\Phi_i\frac{\partial g}{\partial U_i}.
\]
Thus $\mathcal D$ sends polynomials to polynomials.

\begin{lemma}\label{lem:polynomial-system}
If $u$ satisfies such a system and $y=g(u)$ for a polynomial $g$, then
there is a nonzero $P\in\C[T_0,\ldots,T_N]$ such that
$P(y,y',\ldots,y^{(N)})=0$ on $I$.
\end{lemma}

\begin{proof}
For $j\ge0$, induction gives $y^{(j)}=(\mathcal D^jg)(u)$.
The $N+1$ polynomials $g,\mathcal Dg,\ldots,\mathcal D^Ng$ in $N$
variables are algebraically dependent. For completeness, this last
fact follows by counting monomials. If their degrees are at most
$M\ge1$, monomials of total degree at most $L$ in $N+1$ formal inputs
number $\binom{L+N+1}{N+1}$. Their evaluations are polynomials in
$U_1,\ldots,U_N$ of degree at most $ML$, a vector space of dimension
$\binom{ML+N}{N}$. For large $L$ the former number is larger.
A nontrivial linear dependence gives the required nonzero polynomial
$P$. Evaluating it along $u$ proves the assertion.
\end{proof}

\subsection{The transfer argument}
Define actual functions on $(0,\infty)$ by
\[
 v_0(p)=q(p),\qquad v_{j+1}(p)=H^{(j)}(q(p))\quad(j\ge0).
\]
A polynomial identity in these functions means an identity holding for
every $p>0$.

\begin{proposition}\label{prop:transfer}
If a nonzero polynomial over $\C$ vanishes at a finite set of
$q,H,H',\ldots$ in $\C[[q]]$, then $Y$ satisfies a nonzero autonomous
polynomial differential relation on all of $(0,\infty)$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:evaluation} supplies at least one nonzero polynomial
identity in the functions $v_i$. Among all such identities choose one
of least total degree, say $Q(v_0,\ldots,v_n)=0$, with $v_n$ actually
occurring. A polynomial in $v_0$ alone cannot vanish identically,
since $q(p)$ ranges over $(0,1)$. Hence $n\ge1$.

Let $S=\partial Q/\partial X_n$. Characteristic zero and the actual
occurrence of $X_n$ imply $S\ne0$. Its smaller total degree implies
that $S(v_0,\ldots,v_n)$ is not identically zero. Choose $p_0>0$ where
it is nonzero and an open interval $I$ about $p_0$ where it remains
nonzero. On $I$, consider the $N=n+4$ state functions
\[
 (v_0,\ldots,v_n,r,b,w),\qquad
 r=p^{-1},\quad b=p^{2/3},\quad w=S(v_0,\ldots,v_n)^{-1}.
\]
The derivatives of the first $n$ coordinates and of $r,b$ are
\[
 v_0'=2r^3v_0,\qquad
 v_i'=2r^3v_0v_{i+1}\ (1\le i<n),\qquad
 r'=-r^2,\qquad b'=\tfrac23rb.
\]
Differentiating $Q(v)=0$ determines the remaining derivative:
\begin{equation}\label{eq:last-state}
 v_n'=-w\sum_{i=0}^{n-1}Q_{X_i}(v)v_i'.
\end{equation}
Finally,
\[
 w'=-w^2\sum_{i=0}^{n}S_{X_i}(v)v_i'.
\]
After inserting the displayed formulas, every right-hand side is a
polynomial in the state coordinates. Moreover,
$Y=v_1-\tfrac12-\Gamma(4/3)b$ is a polynomial in the state.
Lemma~\ref{lem:polynomial-system} therefore gives a nonzero polynomial
$P$ with $P(Y,Y',\ldots,Y^{(N)})=0$ on $I$.

This last expression is real analytic on the connected interval
$(0,\infty)$. The identity theorem for real-analytic functions extends
its vanishing from $I$ to all of $(0,\infty)$. Notice that $w$ need
only be defined locally; it is the resulting identity in $Y$, whose
derivatives exist everywhere, that is continued.
\end{proof}

\section{Exact Fourier and Airy formulas}
\label{sec:exact-waves}
The separation argument needs an exact integral representation, with all convergence estimates
stated explicitly. We obtain one by first applying Poisson summation,
then identifying the Airy term by its differential equation. All fractional
powers of complex numbers in this section use the principal logarithm.

Put
\[
 h=e^{-i\pi/6},\qquad k=e^{i\pi/6},\qquad
 a=\frac{4\pi^{3/2}}{3\sqrt3}(1-i),\qquad
 \kappa=\left(\frac\pi6\right)^{1/4}e^{-i\pi/8}.
\]
For $t>0$ and $z\in\mathbb C$ define
\[
 J_t(z)=\int_0^\infty e^{-tr^3+zr}\,dr.
\]
The cubic factor makes this integral absolutely convergent for every $z$.
We use the contour definition
\begin{equation}\label{eq:airy-contour}
 \operatorname{Ai}(X)=\frac1{2\pi i}\int_{\mathcal C}
                 e^{w^3/3-Xw}\,dw,
\end{equation}
where $\mathcal C$ follows the ray of argument $-\pi/3$ inward to zero,
then the ray of argument $\pi/3$ outward. The integral and its derivatives
in $X$ converge locally uniformly. An integration by parts gives
$\operatorname{Ai}''(X)=X\operatorname{Ai}(X)$.

For $n\ge1$ let $b_n=2\pi n$, and for $p>0$ put
$\alpha=\alpha(p)=3^{1/3}p^{-2/3}$. Define
\[
 B(p)=2\sum_{n\ge1}\operatorname{Re}\bigl(ikJ_{p^{-2}}(-kb_n)\bigr),
 \qquad
 W_n(p)=\frac{2\pi h}{\alpha}\Ai\!\left(\frac{b_nh}{\alpha}\right).
\]
The following lemma includes convergence of these expressions.

\begin{lemma}[Poisson--Airy identity]\label{lem:poisson-airy}
For every $p>0$, the function $Y$ defined in~\eqref{eq:Y} satisfies
\begin{equation}\label{eq:exact-airy-sum}
 Y(p)=B(p)+\sum_{n\ge1}\bigl(W_n(p)+\overline{W_n(p)}\bigr).
\end{equation}
The real background series and the wave series converge absolutely.
\end{lemma}

\begin{proof}
Apply Poisson summation to $f(r)=e^{-p^{-2}|r|^3}$. This function is twice
continuously differentiable, and $f,f',f''$ are integrable. Its
periodization $\sum_{m\in\Z}f(x+m)$ and the series of its first two
derivatives converge uniformly for $x\in[0,1]$. Two integrations by parts
show absolute summability of its Fourier coefficients. Evaluating its Fourier
series at zero therefore gives (see also~\cite[Ch.~5, \S3]{Stein})
\[
 \sum_{m\ge0}e^{-m^3/p^2}
 =\frac12+\int_0^\infty e^{-r^3/p^2}\,dr
       +2\sum_{n\ge1}\operatorname{Re}J_{p^{-2}}(ib_n).
\]
The zero-frequency integral is $\Gamma(4/3)p^{2/3}$, by the
substitution $u=r^3/p^2$ and $\Gamma(4/3)=\Gamma(1/3)/3$.
To evaluate a nonzero mode, parametrize the two rays in
\eqref{eq:airy-contour} and substitute $w=\alpha r e^{\pm i\pi/3}$.
For $b>0$ and $\alpha=(3t)^{1/3}$ this gives exactly
\[
 2\pi i\operatorname{Ai}(bh/\alpha)
 =\alpha\bigl(e^{i\pi/3}J_t(-kb)
                       -e^{-i\pi/3}J_t(ib)\bigr),
\]
hence
\begin{equation}\label{eq:individual-airy-mode}
 J_t(ib)=ikJ_t(-kb)+\frac{2\pi h}{\alpha}
                      \operatorname{Ai}(bh/\alpha).
\end{equation}
For summability of the background, subtract its purely imaginary leading term:
\[
 ikJ_t(-kb)-\frac{i}{b}
   =ik\int_0^\infty e^{-kbr}(e^{-tr^3}-1)\,dr.
\]
Since $|1-e^{-tr^3}|\le tr^3$,
\[
 \left|\operatorname{Re}\bigl(ikJ_t(-kb)\bigr)\right|
 \le \frac{6t}{(b\operatorname{Re}k)^4}.
\]
Thus the real background is absolutely summable. The wave summability also
follows directly from Lemma~\ref{lem:exact-wave-kernel} below (so the identity
can first be established for finite partial sums).
\end{proof}

\begin{remark}\label{rem:poisson-order}
The real part is taken before summation. Integration by parts gives
$J_t(ib_n)=i/b_n+O(b_n^{-2})$ as $n\to\infty$ with $t$ fixed, so the complex series
$\sum_nJ_t(ib_n)$ diverges. Consequently
$2\Rea\sum_nJ_t(ib_n)$ would be an undefined expression.
The same distinction applies to the rotated background.
\end{remark}

\subsection{The normalized Airy kernel}
For complex $z$ with $\operatorname{Re}z>-2$ define
\begin{equation}\label{eq:beta-kernel}
 \mathcal B(z)=\frac1{\Gamma(5/6)\Gamma(1/6)}
 \int_0^1 s^{-1/6}(1-s)^{-5/6}(1+zs/2)^{-1/6}\,ds.
\end{equation}
The beta identity
$\int_0^1s^{x-1}(1-s)^{y-1}\dd s=\Gamma(x)\Gamma(y)/\Gamma(x+y)$
for $x,y>0$ gives $\mathcal B(0)=1$. The integral is holomorphic
on this half-plane, by domination on compact subsets. If $\operatorname{Re}z\ge0$,
then $|\mathcal B(z)|\le1$.
For a function $F$ on $[0,\infty)$ define its normalized Laplace transform,
when the integral converges, by
\[
 \mathcal L F(p)=p\int_0^\infty e^{-pu}F(u)\,du.
\]

For $n\ge1$ let $c_n=an^{3/2}$ and $E_n(u)=\mathcal B(u/c_n)$.
The number $c_n$ is the complex exponential \emph{rate} of $W_n$.

\begin{lemma}[Exact wave kernel]\label{lem:exact-wave-kernel}
The function $E_n$ is analytic on a neighborhood of $[0,\infty)$,
$E_n(0)=1$, and $|E_n(u)|\le1$ for $u\ge0$. For every $p>0$,
\begin{equation}\label{eq:wave-laplace}
 W_n(p)=\kappa n^{-1/4}p^{1/2}e^{-c_np}\mathcal L E_n(p).
\end{equation}
\end{lemma}

\begin{proof}
We first prove, on the ray $X=hr$, $r>0$, the exact formula
\begin{equation}\label{eq:airy-kummer}
 \operatorname{Ai}(X)=
 \frac{e^{-z}}{2\sqrt\pi X^{1/4}\Gamma(5/6)}
 \int_0^\infty e^{-v}v^{-1/6}(1+v/(2z))^{-1/6}\,dv,
 \qquad z=\frac23X^{3/2}.
\end{equation}
This is the classical Airy integral representation~\cite[9.5.8]{DLMF}; the following
argument checks its normalization and branch choices on the required ray.
Set
\[
 T(z)=\int_0^\infty e^{-v}v^{-1/6}(v+2z)^{-1/6}\,dv,
 \qquad
 G(X)=C_0e^{-z}T(z),\quad
 C_0=\frac{3^{-1/6}2^{-2/3}}{\sqrt\pi\Gamma(5/6)}.
\]
On the required ray, $\arg(2z)=-\pi/4$ and
$\arg(1+v/(2z))\in[0,\pi/4)$ for $v\ge0$. Thus
$(v+2z)^{-1/6}=(2z)^{-1/6}(1+v/(2z))^{-1/6}$
with the stated principal powers. This identifies $G$ with the
right-hand side of~\eqref{eq:airy-kummer}.
On $\operatorname{Re}z>0$, differentiation under the integral is valid on
compact subsets. If $w=e^{-v}v^{-1/6}(v+2z)^{-1/6}$, direct differentiation gives
\[
 3zT''+(1-6z)T'-T
  =\int_0^\infty\frac{d}{dv}\left(\frac{vw}{v+2z}\right)\,dv=0.
\]
The primitive tends to zero at both endpoints. Since
$dz/dX=X^{1/2}$, the displayed equation is equivalent to $G''(X)=XG(X)$.

For $X=hr$, the parameter $z$ has argument $-\pi/4$. The real part of
$(v+2z)^{-1/6}$ is strictly positive, so $T(z)\ne0$.
Moreover, $G(hr)$ and its first radial derivative decay exponentially
as $r\to\infty$. For example, $|v+2z|\ge v+2\operatorname{Re}z$
gives $T(z)=O(r^{-1/4})$ and $T'(z)=O(r^{-7/4})$.
In contrast, the contour representation \eqref{eq:airy-contour} shows directly
that $\operatorname{Ai}(hr)$ and its first radial derivative are bounded:
on the two contour rays,
$\operatorname{Re}(he^{\pm i\pi/3})\ge0$, and the cubic factor is $e^{-s^3/3}$.
Write the two radial functions as $u(r)=\Ai(hr)$ and $v(r)=G(hr)$.
Both solve the equation $f''(r)=h^3rf(r)$. Their \emph{Wronskian}
$W(r)=u(r)v'(r)-u'(r)v(r)$ satisfies
$W'=uv''-u''v=0$, and tends to zero at infinity by the bounds just
proved. Thus $W=0$. Since $v(r)\ne0$, the derivative of $u/v$
is zero, and their ratio is constant.

At zero, dominated convergence gives $G(0)=C_0\Gamma(2/3)$, whereas the
contour gives
\[
 \operatorname{Ai}(0)=\frac{3^{-1/6}\Gamma(1/3)}{2\pi}.
\]
The duplication formula
$\Gamma(1/3)\Gamma(5/6)=2^{1/3}\sqrt\pi\Gamma(2/3)$
shows that these values agree. This proves \eqref{eq:airy-kummer}.

To identify its kernel, use the elementary beta--gamma identity: if $V$ has
density $e^{-v}$ on $(0,\infty)$ and $S$ has density
$s^{-1/6}(1-s)^{-5/6}/(\Gamma(5/6)\Gamma(1/6))$ on $(0,1)$, independently,
then $VS$ has density $e^{-y}y^{-1/6}/\Gamma(5/6)$.
Indeed, the change of variables $y=vs$ and $r=v(1-s)$ transforms their
joint density into
\[
 \frac{e^{-y-r}y^{-1/6}r^{-5/6}}
      {\Gamma(5/6)\Gamma(1/6)}\,dy\,dr.
\]
Applying this identity to $(1+y/(2z))^{-1/6}$ gives
\[
 \int_0^\infty e^{-v}\mathcal B(v/z)\,dv
 =\frac1{\Gamma(5/6)}\int_0^\infty
          e^{-y}y^{-1/6}(1+y/(2z))^{-1/6}\,dy.
\]
All these integrals are absolutely convergent. With
$X=b_nh/\alpha$ we have $z=c_np$ and
\[
 \frac{2\pi h}{\alpha}\cdot\frac1{2\sqrt\pi X^{1/4}}
       =\kappa n^{-1/4}p^{1/2}.
\]
Finally, substitute $v=pu$ in the normalized Laplace transform.
This proves \eqref{eq:wave-laplace} and all the kernel assertions.
\end{proof}

\subsection{Ordinary derivatives and a common bound}
For nonnegative integers $m$ define
\[
 M_{n,m}(p)=\int_0^\infty e^{-pu}u^mE_n(u)\,du.
\]
Differentiation under the integral gives $M_{n,m}'=-M_{n,m+1}$ and
\begin{equation}\label{eq:moment-bound}
 |M_{n,m}(p)|\le m!p^{-m-1},\qquad p>0.
\end{equation}
For a real number $d$ and an integer $s\ge0$, write
$(d)_{\underline s}=d(d-1)\cdots(d-s+1)$, with value $1$ if $s=0$.

For $j\ge0$ define the \emph{amplitude} $A_{j,n}$ by
$W_n^{(j)}(p)=e^{-c_np}A_{j,n}(p)$; thus an amplitude is the factor
remaining after the specified exponential has been removed.

\begin{lemma}[Derivative amplitudes]\label{lem:derivative-amplitudes}
For every $j\ge0$,
\begin{equation}\label{eq:amplitude-explicit}
 A_{j,n}(p)=\kappa n^{-1/4}
 \sum_{r+s+t=j}\frac{j!}{r!s!t!}(-c_n)^r
 (3/2)_{\underline s}(-1)^t p^{3/2-s}M_{n,t}(p).
\end{equation}
For each fixed $j$ there is a constant $K_j$ such that
\begin{equation}\label{eq:amplitude-budget}
 |A_{j,n}(p)|\le K_jp^{1/2}n^{3j/2-1/4}
 \quad(n\ge1,\ p\ge1),
\end{equation}
and for each fixed $n$,
\begin{equation}\label{eq:amplitude-leading}
 p^{-1/2}A_{j,n}(p)\longrightarrow \kappa n^{-1/4}(-c_n)^j.
\end{equation}
The series of the $j$th derivatives of the waves converges uniformly on every
compact subinterval of $(0,\infty)$.
\end{lemma}

\begin{proof}
Since \eqref{eq:wave-laplace} is
$W_n=\kappa n^{-1/4}e^{-c_np}p^{3/2}M_{n,0}$, Leibniz's rule gives
\eqref{eq:amplitude-explicit}. Bound its terms using
\eqref{eq:moment-bound}. For $p\ge1$,
$p^{3/2-s}|M_{n,t}(p)|\le t!p^{1/2-s-t}\le t!p^{1/2}$;
also $|c_n|^r\le\max(1,|a|)^j n^{3j/2}$.
This proves \eqref{eq:amplitude-budget}.

The substitution $u=v/p$ and dominated convergence give
$pM_{n,0}(p)=\int_0^\infty e^{-v}E_n(v/p)\,dv\to1$.
In \eqref{eq:amplitude-explicit}, the term $r=j,s=t=0$ therefore has the
limit in \eqref{eq:amplitude-leading}; after division by $p^{1/2}$ all
other terms are $O(p^{-s-t})=o(1)$.
On any interval $p_0\le p\le p_1$ with $p_0>0$, the same termwise estimates
give a constant times
$n^{3j/2-1/4}e^{-p_0(\operatorname{Re}a)n^{3/2}}$, a summable majorant.
Thus the series may be differentiated any fixed number of times.
\end{proof}

\section{An analytic Laplace kernel for the background}
\label{sec:background}

We express the background $B$ as a normalized Laplace transform
with an analytic kernel. This will place its derivatives in the
same amplitude algebra as the waves.

\subsection{The inverse of a cubic phase}
Fix $b>0$ and retain $k=e^{i\pi/6}$. Define
\[
 f_b(y)=y^3+kby,\qquad a_b=b\Rea k>0,
\]
and the closed sector
\[
 S=\{y\in\C:\Rea y\ge0,
              -\Rea y/\sqrt3\le\Ima y\le0\}.
\]

\begin{lemma}\label{lem:inverse}
For every $v\ge0$ there is a unique $y_b(v)\in S$ with
$f_b(y_b(v))=v$. This inverse has a holomorphic extension near each
point of $[0,\infty)$, and
\begin{equation}\label{eq:inverse-bounds}
 y_b(0)=0,\qquad
 y_b'(v)=\frac1{3y_b(v)^2+kb},\qquad
 |y_b(v)|\le\frac{v}{a_b},\qquad |y_b'(v)|\le\frac1{a_b}.
\end{equation}
\end{lemma}

\begin{proof}
If $x,y\in S$, each nonzero product among $x^2,xy,y^2$ has argument in
$[-\pi/3,0]$, so each has nonnegative real part. Therefore
\begin{equation}\label{eq:phase-distance}
 |f_b(x)-f_b(y)|
 =|x-y|\,|x^2+xy+y^2+kb|\ge a_b|x-y|.
\end{equation}
This proves uniqueness. Also $\Rea(3y^2+kb)\ge a_b$ on $S$.

For existence, let $u\ge0$ and define
\[
 \tau(u)=\frac1{\sqrt3(1+u^2)},\qquad
 s(u)=u\sqrt{\frac{a_b}{3-\tau(u)^2}},\qquad
 y(u)=s(u)(1-i\tau(u)).
\]
The denominator is positive and $y(u)\in S$. For $u>0$, the identity
$s(u)^2(3-\tau(u)^2)=a_bu^2$ gives
\[
 \Ima f_b(y(u))
 =s(u)\{-s(u)^2\tau(u)(3-\tau(u)^2)
              +a_b(1/\sqrt3-\tau(u))\}=0.
\]
The same assertion holds at $u=0$. Moreover,
\[
 \Rea f_b(y(u))\ge a_bs(u)
       \ge a_b\sqrt{a_b/3}\,u.
\]
Thus the image is a continuous nonnegative real function starting at
zero and tending to infinity. The intermediate value theorem proves
existence for every $v\ge0$.

Inequality~\eqref{eq:phase-distance} shows that the inverse on the ray
is Lipschitz continuous. Since $f_b'$ never vanishes at these roots,
the complex inverse function theorem gives a local holomorphic
inverse at each of them. Continuity and uniqueness identify it with
$y_b$ on the nearby real ray. The derivative formula follows by
differentiation; its bound follows from $\Rea f_b'\ge a_b$.
Taking $y=0$ in~\eqref{eq:phase-distance} gives the bound on $y_b(v)$.
\end{proof}

\subsection{Straightening the integration path}
On $[0,\infty)$ define
\begin{equation}\label{eq:background-mode-kernel}
 \psi_b(v)=\frac{ik}{3y_b(v)^2+kb}-\frac{i}{b},\qquad
 K_b(v)=2\Rea\psi_b(v).
\end{equation}
The subtraction is purely imaginary and changes no real part.

\begin{lemma}\label{lem:background-mode}
For every $p,b>0$,
\begin{equation}\label{eq:background-mode-laplace}
 2\Rea\bigl(ikJ_{p^{-2}}(-kb)\bigr)=\Lap K_b(p).
\end{equation}
The kernel $K_b$ is holomorphic on a neighborhood of the positive ray
after extension from its real values, and
\begin{equation}\label{eq:kernel-mode-bound}
 |K_b(v)|\le\frac{6v^2}{(\Rea k)^3b^4}\qquad(v\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Scaling the integration variable by $p$ gives
\[
 J_{p^{-2}}(-kb)=p\int_0^\infty e^{-pf_b(y)}\dd y.
\]
For a finite endpoint $y_b(V)=s+i\eta$, compare the real segment
from $0$ to $s$ with the inverse curve $v\mapsto y_b(v)$, $0\le v\le V$.
Join their endpoints by the vertical segment at real part $s$.
For $-s/\sqrt3\le w\le0$,
\[
 \Rea f_b(s+iw)=s^3-3sw^2
       +b\bigl((\Rea k)s-(\Ima k)w\bigr)\ge a_bs.
\]
The connector integral is consequently at most
$(s/\sqrt3)e^{-pa_bs}$ in absolute value.
The integrand is entire, so the two integrals differ only by this
connector. As $V\to\infty$, also $s\to\infty$: otherwise $y_b(V)$
would stay bounded in $S$, contradicting $f_b(y_b(V))=V$.
The connector therefore tends to zero. On the inverse curve,
$\dd y=y_b'(v)\dd v$. The bound in~\eqref{eq:inverse-bounds} justifies
the resulting improper integral, and gives
\[
 \int_0^\infty e^{-pf_b(y)}\dd y
   =\int_0^\infty\frac{e^{-pv}}{3y_b(v)^2+kb}\dd v.
\]
Taking the real part after multiplication by $ikp$ proves
\eqref{eq:background-mode-laplace}.

The exact identity
\[
 \psi_b(v)=-\frac{3i\,y_b(v)^2}{b(3y_b(v)^2+kb)}
\]
together with~\eqref{eq:inverse-bounds} gives
$|\psi_b(v)|\le3v^2/(ba_b^3)$, hence
\eqref{eq:kernel-mode-bound}.
Finally, near a real point extend $\psi_b$ holomorphically by
Lemma~\ref{lem:inverse}, and extend $K_b$ by
\begin{equation}\label{eq:reflected-kernel}
 \widetilde K_b(z)=\psi_b(z)+\overline{\psi_b(\overline z)}.
\end{equation}
This is a holomorphic function of $z$ on the common reflected
neighborhood. It agrees with $K_b$ on the real axis. Local extensions
agree on overlaps by the identity theorem, after restricting to disks
centered on the real ray. Their union gives the required neighborhood.
\end{proof}

\subsection{Summing the kernels and differentiating}
Set
\begin{equation}\label{eq:full-background-kernel}
 K(v)=\sum_{n\ge1}K_{b_n}(v),\qquad b_n=2\pi n.
\end{equation}
The estimate in~\eqref{eq:kernel-mode-bound} proves absolute convergence
and a bound $|K(v)|\le C_Bv^2$ on $v\ge0$, where
$C_B=6(\Rea k)^{-3}\sum_{n\ge1}b_n^{-4}<\infty$.

\begin{proposition}\label{prop:background-kernel}
The function $K$ extends holomorphically to a neighborhood of
$[0,\infty)$, and $B(p)=\Lap K(p)$ for every $p>0$.
For $j\ge1$,
\begin{equation}\label{eq:background-jets}
 B^{(j)}(p)=p\int_0^\infty e^{-pv}(-v)^jK(v)\dd v
          +j\int_0^\infty e^{-pv}(-v)^{j-1}K(v)\dd v.
\end{equation}
For every $j\ge0$, $B^{(j)}(p)=O(p^{-j-2})$.
\end{proposition}

\begin{proof}
We first establish analyticity of the infinite sum.
The inverse functions satisfy the scaling identity
\[
 y_b(v)=\sqrt b\,y_1(v/b^{3/2}),
\]
because both sides lie in $S$ and solve the same cubic equation.
Near zero, the inverse function theorem then gives the holomorphic
identity
\[
 \psi_b(z)=b^{-1}\psi_1(z/b^{3/2}).
\]
Both $\psi_1(0)$ and $\psi_1'(0)$ vanish. Fix $R>0$.
The Taylor bound $|\psi_1(z)|\le C|z|^2$ near zero implies, for all
sufficiently large $b$,
\[
 |\psi_b(z)|\le C|z|^2b^{-4}\qquad(|z|\le R).
\]
These extensions agree with the inverse on the real ray on the relevant
real segment by uniqueness and continuation. The same estimate
holds for the reflected term in~\eqref{eq:reflected-kernel}.
Thus the tail of~\eqref{eq:full-background-kernel} converges normally
on every fixed disk after finitely many modes have been omitted.
Near a prescribed real $v_0\ge0$, choose local inverse disks for the
remaining finitely many modes. Adding them to that holomorphic tail
proves analyticity near $v_0$. The local sums agree on overlapping
real-centered disks, giving one neighborhood of the entire ray.

The quadratic real-axis bound and $\sum_n b_n^{-4}<\infty$ permit
interchanging the sum with the Laplace integral. Applying
Lemma~\ref{lem:background-mode} termwise gives $B=\Lap K$.
On a compact interval $[p_0,p_1]\subset(0,\infty)$, all terms
obtained by differentiating $p e^{-pv}K(v)$ $j$ times are dominated
by a constant times $e^{-p_0v}(1+v)^{j+2}$.
Differentiation under the integral and the product rule give
\eqref{eq:background-jets}.
Finally, using $\int_0^\infty e^{-pv}v^m\dd v=m!p^{-m-1}$ yields,
for $j\ge1$,
\[
 |B^{(j)}(p)|\le C_B\{(j+2)!+j(j+1)!\}p^{-j-2}.
\]
For $j=0$ the bound is $2C_Bp^{-2}$.
\end{proof}

Combining the last proposition with the wave bounds proves the exact
derivative expansion
\begin{equation}\label{eq:exact-jet-expansion}
 Y^{(j)}(p)=B^{(j)}(p)+\sum_{n\ge1}
 \left(e^{-c_np}A_{j,n}(p)
       +e^{-\overline c_np}\overline{A_{j,n}(p)}\right).
\end{equation}
Every series here is absolutely convergent and may be differentiated
any fixed number of times on compact subintervals of $(0,\infty)$.
Complex conjugation commutes with differentiation in the real
variable $p$.

\section{An algebra of Laplace amplitudes}
\label{sec:laplace-algebra}

An asymptotic expansion does not, by itself, distinguish a zero function
from a nonzero exponentially small one. The argument needs a class of
amplitudes in which such ambiguity cannot occur, and that class must be
closed under all finite sums and products arising from a polynomial.
We construct it here by convolution of analytic kernels.

\subsection{Kernels, convolution, and first terms}
Call a function $F:[0,\infty)\to\C$ an \emph{admissible kernel} if
it extends holomorphically to an open connected neighborhood of
$[0,\infty)$ and there are constants $C,D\ge0$ such that
$|F(u)|\le Ce^{Du}$ for $u\ge0$.
For $p>D$ its normalized Laplace transform is
$\Lap F(p)=p\int_0^\infty e^{-pu}F(u)\dd u$, as above.
For two kernels define their \emph{convolution} on the real ray by
\[
 (F*G)(u)=\int_0^u F(v)G(u-v)\dd v.
\]

\begin{lemma}\label{lem:kernel-algebra}
Admissible kernels are closed under finite sums, complex scalar
multiplication, multiplication by a polynomial in $u$, complex
conjugation on the real ray, and convolution. On a sufficiently large
tail,
\begin{equation}\label{eq:laplace-product}
 \Lap(F+G)=\Lap F+\Lap G,\qquad
 (\Lap F)(\Lap G)=p\Lap(F*G),\qquad \Lap1=1.
\end{equation}
\end{lemma}

\begin{proof}
The first four closure assertions follow directly from the definition;
for conjugation use the reflected extension
$z\mapsto\overline{F(\overline z)}$.
For convolution, take a common open neighborhood $U$ on which both
kernels are holomorphic. The set
\[
 V=\{z\in U:tz\in U\text{ for every }0\le t\le1\}
\]
is open by compactness of each segment, contains $[0,\infty)$, and is
star-shaped about zero. On $V$ the formula
\[
 z\int_0^1 F(tz)G((1-t)z)\dd t
\]
is holomorphic, as follows by differentiation on compact subsets.
It extends $F*G$ from the real ray. If $|F(u)|\le C_1e^{D_1u}$ and
$|G(u)|\le C_2e^{D_2u}$, then
\[
 |(F*G)(u)|\le C_1C_2u\,e^{\max(D_1,D_2)u},
\]
which is again of exponential growth.
For sufficiently large $p$ all double integrals are absolutely
convergent. Fubini's theorem and the substitution $u=v+w$ prove
\eqref{eq:laplace-product}. The last identity is the elementary
integral $p\int_0^\infty e^{-pu}\dd u=1$.
\end{proof}

\begin{lemma}[First nonzero Laplace term]\label{lem:watson}
Let $F$ be an admissible kernel. Either $F$ vanishes on the whole
positive ray, or there is a least integer $r\ge0$ with
$F^{(r)}(0)\ne0$. In the latter case,
\begin{equation}\label{eq:watson}
 \Lap F(p)=F^{(r)}(0)p^{-r}+O(p^{-r-1}).
\end{equation}
\end{lemma}

\begin{proof}
If all derivatives at zero vanish, the convergent Taylor series
vanishes near zero. The holomorphic identity theorem on the connected
neighborhood then gives vanishing on the whole ray.
Otherwise write
$F(u)=F^{(r)}(0)u^r/r!+O(u^{r+1})$ near zero and split the Laplace
integral at a fixed small $\varepsilon>0$.
The Taylor remainder contributes $O(p^{-r-1})$ after the outside
factor $p$ is included. Extending the leading monomial integral to
infinity changes it by an exponentially small term, and
\[
 p\int_0^\infty e^{-pu}u^r\dd u=r!p^{-r}.
\]
The growth bound on $F$ makes the remaining tail at most a constant
times $p(p-D)^{-1}e^{-(p-D)\varepsilon}$. This proves the formula.
It is the elementary form of Watson's lemma~\cite[\S2.3(ii)]{DLMF}.
\end{proof}

\subsection{Germs and the two power classes}
Two functions defined on tails are equivalent if they agree on some
smaller tail. Their equivalence classes are called \emph{germs at
$+\infty$}. Pointwise addition and multiplication define a commutative
ring $\mathcal R$ of such complex-valued germs. We write $[f]$ for the
germ of $f$. Constants embed injectively in $\mathcal R$.
A germ $[f]$ is a \emph{unit}, meaning it has a multiplicative inverse,
exactly when $f(p)\ne0$ everywhere on some tail: its inverse is then
the germ of $1/f$. We will not assume that $\mathcal R$ is a field
or that it has no zero divisors.

For $\epsilon\in\{0,\tfrac12\}$, let $\mathcal A_\epsilon$ consist
of germs represented on a tail as
\begin{equation}\label{eq:amplitude-class}
 p^{m+\epsilon}\Lap F(p),\qquad m\in\Z,
 \quad F\text{ an admissible kernel}.
\end{equation}
The zero germ belongs to both classes. Put
$\mathcal A=\mathcal A_0+\mathcal A_{1/2}$.

\begin{proposition}\label{prop:amplitude-algebra}
The set $\mathcal A$ is a $\C$-subalgebra of $\mathcal R$.
Every nonzero $f\in\mathcal A$ has a first nonzero power: there are
$s\in\tfrac12\Z$ and $\gamma\in\C\setminus\{0\}$ such that any
representative of $f$ satisfies
\begin{equation}\label{eq:leading-amplitude}
 f(p)=p^s(\gamma+o(1)).
\end{equation}
\end{proposition}

\begin{proof}
To add expressions with different outside powers in the same class,
we first align those powers. Convolving a kernel with the constant
kernel $1$ gives, by~\eqref{eq:laplace-product},
\[
 p^{m+\epsilon}\Lap F
   =p^{m+1+\epsilon}\Lap(F*1).
\]
Repeated convolution therefore raises the outside exponent by any
nonnegative integer without changing the represented function.
For finitely many expressions choose the largest outside integer
exponent, raise each to that exponent, and add the kernels.
This proves closure under finite addition within each class.

The product identity in~\eqref{eq:laplace-product} adds the outside
powers and one more integer. Consequently
\[
 \mathcal A_0\mathcal A_0\subseteq\mathcal A_0,\qquad
 \mathcal A_0\mathcal A_{1/2}\subseteq\mathcal A_{1/2},\qquad
 \mathcal A_{1/2}\mathcal A_{1/2}\subseteq\mathcal A_0.
\]
Constants belong to $\mathcal A_0$ because $\Lap c=c$.
All closure assertions follow.

By Lemma~\ref{lem:watson}, a nonzero expression of the
form~\eqref{eq:amplitude-class} has leading exponent
$m+\epsilon-r$ for an integer $r\ge0$.
Write $f=f_0+f_{1/2}$ with $f_\epsilon\in\mathcal A_\epsilon$.
If only one summand is nonzero, the conclusion follows immediately.
If both are nonzero, their leading exponents lie in the disjoint sets
$\Z$ and $\tfrac12+\Z$. The larger exponent dominates the sum and
its coefficient is nonzero. This proves~\eqref{eq:leading-amplitude}.
\end{proof}

\begin{corollary}\label{cor:jet-amplitudes}
For every $j\ge0$ and $n\ge1$, the germs of $B^{(j)}$ lie in
$\mathcal A_0$, and those of $A_{j,n}$ and
$\overline{A_{j,n}}$ lie in $\mathcal A_{1/2}$.
Every finite sum of finite products of these functions therefore
has its germ in $\mathcal A$.
\end{corollary}

\begin{proof}
The kernels $u^mK(u)$ from Proposition~\ref{prop:background-kernel}
are admissible. Formula~\eqref{eq:background-jets} expresses
$B^{(j)}$ as a sum of normalized Laplace transforms with integer
outside powers, and $B=\Lap K$ handles $j=0$.
The kernels $u^mE_n(u)$ are admissible by
Lemma~\ref{lem:exact-wave-kernel}. Since
$M_{n,m}=p^{-1}\Lap(u^mE_n)$,
formula~\eqref{eq:amplitude-explicit} expresses each $A_{j,n}$ as a
finite sum with outside powers $p^{1/2-s}$, $s\in\N$.
Conjugation preserves this form. Apply
Proposition~\ref{prop:amplitude-algebra}.
\end{proof}

\begin{remark}
Products of two half-integer amplitudes belong to the integer
class, so cancellations must be collected within each class before
applying the first-term argument. Convolution handles these
cancellations exactly. For more general Borel--Laplace methods,
see~\cite{Sauzin}.
\end{remark}

\section{Separation of the complex exponential rates}
\label{sec:separation}

We now prove that a polynomial identity in the actual functions
$Y^{(j)}$ gives a separate identity at each complex rate. Two issues
must be addressed: different imaginary parts can have the same real
decay, and there are infinitely many modes. A finite-frequency lemma
handles the first; a summable uniform estimate handles the second.

For distinct real numbers $b_1,\ldots,b_s$ and complex numbers
$\gamma_1,\ldots,\gamma_s$, call
$T(p)=\sum_{i=1}^s\gamma_i e^{ib_ip}$ a \emph{finite trigonometric
sum}.

\begin{lemma}\label{lem:oscillation}
If a finite trigonometric sum $T(p)$ tends to zero as $p\to\infty$,
then all its coefficients are zero.
\end{lemma}

\begin{proof}
Fix $k$ and a lower endpoint $p_0$.
The average
\[
 \frac1{R-p_0}\int_{p_0}^R T(p)e^{-ib_kp}\dd p
\]
tends to zero because $T(p)\to0$. Its $k$th summand is exactly
$\gamma_k$. Each other summand tends to zero, since the integral
of $e^{i(b_i-b_k)p}$ is bounded independently of $R$.
Thus $\gamma_k=0$.
\end{proof}

\subsection{Expanding a polynomial and bounding its tail}
Fix $J\ge1$ and a polynomial $P\in\C[X_0,\ldots,X_{J-1}]$ of
total degree at most $d$. In each monomial substitute
\eqref{eq:exact-jet-expansion} and distribute the finite product.
Label the resulting terms by a countable set $I_P$. A label records
the original monomial and, for each factor, the choice of a background
or of a signed mode. Thus the expanded expression has the form
\begin{equation}\label{eq:ungrouped}
 P(Y,Y',\ldots,Y^{(J-1)})
      =\sum_{\nu\in I_P}e^{-\lambda_\nu p}a_\nu(p).
\end{equation}
Here $\lambda_\nu$ is a sum of at most $d$ numbers chosen from
$c_n$ and $\overline c_n$, and $a_\nu$ is a constant times a product
of background derivatives and wave amplitudes. Background factors
contribute zero to $\lambda_\nu$. The empty product has rate zero.
Let $\Lambda_P$ be the set of these complex rates and put
\begin{equation}\label{eq:grouped-amplitudes}
 C_\lambda(p)=\sum_{\nu:\lambda_\nu=\lambda}a_\nu(p)
                  \qquad(\lambda\in\Lambda_P).
\end{equation}
The next lemma proves, in particular, that each such sum is finite.

\begin{lemma}\label{lem:common-budget}
The set $\{\lambda\in\Lambda_P:\Rea\lambda\le R\}$ is finite for
every real $R$. Every fiber in~\eqref{eq:grouped-amplitudes} is finite.
There are nonnegative numbers $W_\lambda$ such that
\begin{equation}\label{eq:budget}
 |C_\lambda(p)|\le p^{d/2}W_\lambda\quad(p\ge1),\qquad
 \sum_{\lambda\in\Lambda_P}W_\lambda e^{-\Rea\lambda}<\infty.
\end{equation}
The expansion~\eqref{eq:ungrouped} is absolutely convergent, and may
be grouped as $\sum_{\lambda\in\Lambda_P}e^{-\lambda p}C_\lambda(p)$.
Every $[C_\lambda]$ belongs to $\mathcal A$.
\end{lemma}

\begin{proof}
Let $\rho=\Rea a>0$. Each selected wave with index $n$ contributes
$\rho n^{3/2}$ to the real part of the rate. For $R<0$ there are no such labels. For $R\ge0$, if that real part is at
most $R$, every selected index satisfies
$n\le(R/\rho)^{2/3}$. There are at most $d$ selected waves, finitely
many monomials, and finitely many choices of their signs and
positions. This proves finiteness of all labels below a real-rate
ceiling, hence both finiteness assertions.

For $p\ge1$, Proposition~\ref{prop:background-kernel} bounds every
background derivative occurring here by a constant.
Lemma~\ref{lem:derivative-amplitudes} bounds every selected wave
amplitude by a constant times $p^{1/2}n^{3J/2}$.
Thus for each label there is a nonnegative weight $w_\nu$ with
$|a_\nu(p)|\le p^{d/2}w_\nu$, and
\[
 \sum_{\nu\in I_P}w_\nu e^{-\Rea\lambda_\nu}<\infty.
\]
Indeed this sum is bounded by a finite sum of finite powers of
$1+\sum_{n\ge1}n^{3J/2}e^{-\rho n^{3/2}}$, which converges.
Taking $W_\lambda=\sum_{\lambda_\nu=\lambda}w_\nu$ proves
\eqref{eq:budget}. For arbitrary fixed $p>0$, the compact-interval
versions of the same derivative estimates prove absolute convergence
of~\eqref{eq:ungrouped}. Absolute convergence justifies both product
expansion and regrouping. Finally each $C_\lambda$ is a finite sum
of products from Corollary~\ref{cor:jet-amplitudes}, so belongs to
$\mathcal A$ as a germ.
\end{proof}

\begin{proposition}\label{prop:separation}
If $P(Y,Y',\ldots,Y^{(J-1)})=0$ on a tail, then
$[C_\lambda]=0$ in $\mathcal R$ for every $\lambda\in\Lambda_P$.
\end{proposition}

Here, each coefficient vanishes on a tail that may depend on its rate.
The ring of germs records precisely this conclusion.

\begin{proof}
Suppose some $[C_\lambda]$ is nonzero. By local finiteness in
Lemma~\ref{lem:common-budget}, the real parts of such rates have a
least value, say $r$. There are only finitely many rates of real
part at most $r$. Every coefficient with real part less than $r$
vanishes on a common tail, since it is a zero germ and this is a
finite collection. The zero germs within the cluster of real part
$r$ can also be discarded on a common tail, since that cluster is finite.

The rates with real part larger than $r$, if any, have real part at
least $r+\delta$ for some $\delta>0$, again by local finiteness.
Equation~\eqref{eq:budget} gives the explicit estimate
\begin{equation}\label{eq:tail-gap}
 \sum_{\Rea\lambda>r}
   e^{(r-\Rea\lambda)p}|C_\lambda(p)|
 \le p^{d/2}e^r e^{-\delta(p-1)}
       \sum_{\lambda\in\Lambda_P}W_\lambda e^{-\Rea\lambda}
 \qquad(p\ge1).
\end{equation}
If there are no higher rates, this tail is zero.

Among the nonzero germs with real part $r$, use
Proposition~\ref{prop:amplitude-algebra} to write
$C_\lambda(p)=p^{s_\lambda}(\gamma_\lambda+o(1))$ with
$\gamma_\lambda\ne0$. This is a nonempty finite collection.
Let $s$ be its largest exponent. Multiply the grouped zero identity
by $e^{rp}p^{-s}$. The lower rates vanish exactly on a tail,
the higher rates tend to zero by~\eqref{eq:tail-gap}, and terms at
real part $r$ with a smaller power tend to zero. We obtain
\[
 \sum_{\substack{\Rea\lambda=r\,,\ s_\lambda=s}}
        \gamma_\lambda e^{-i(\Ima\lambda)p}\longrightarrow0.
\]
Distinct complex rates with the same real part have distinct
imaginary parts. Lemma~\ref{lem:oscillation} forces every displayed
$\gamma_\lambda$ to vanish, a contradiction.
\end{proof}

\section{Squarefree coordinates and marked formal series}
\label{sec:marks}

The separation theorem distinguishes complete complex rates. To use
formal differentiation we must identify those rates with monomials
without either losing a genuine collision or inventing a new one.
The squarefree decomposition of the mode index supplies these
coordinates.

\subsection{Independence of squarefree radicals}
A positive integer is \emph{squarefree} if it is not divisible by the
square of a prime. Let $\mathcal S$ denote the set of positive
squarefree integers, including $1$.
Unique factorization gives a unique decomposition
\begin{equation}\label{eq:squarefree}
 n=dk^2,\qquad d\in\mathcal S,\quad k\ge1,
 \qquad n^{3/2}=d\sqrt d\,k^3.
\end{equation}

\begin{lemma}\label{lem:radicals}
The numbers $d\sqrt d$, $d\in\mathcal S$, are linearly independent
over $\Q$.
\end{lemma}

\begin{proof}
It suffices to prove independence of the square roots in any finite
collection. Let $p_1,\ldots,p_s$ be all primes appearing in that
collection and let $L_j=\Q(\sqrt{p_1},\ldots,\sqrt{p_j})$.
Two nonzero rational numbers have the same \emph{square class}
if their quotient is a square in $\Q$. We recall why adjoining each
square root doubles the degree. Inductively, if a nonzero rational number $x$ has a square root in
$L_j$, its square class is a product of the classes of
$p_1,\ldots,p_j$. This is clear for $j=0$.
Assuming it for $j-1$, $p_j$ cannot be a square in $L_{j-1}$, by
unique prime factorization in $\Q$. Hence every element of $L_j$
has a unique form $u+v\sqrt{p_j}$, $u,v\in L_{j-1}$.
If its square is rational, the coefficient $2uv$ of $\sqrt{p_j}$
is zero. Either $v=0$, reducing to $j-1$, or $u=0$, reducing to the
rational number $x/p_j$. This proves the induction claim and the
degree assertion.

It follows that the $2^s$ products
$\prod_{i\in T}\sqrt{p_i}$, $T\subseteq\{1,\ldots,s\}$, form a
$\Q$-basis of $L_s$. Distinct squarefree integers give distinct such
basis elements, including the empty product for $d=1$. Their square
roots are therefore linearly independent. Multiplying each by its
nonzero rational number $d$ preserves independence.
\end{proof}

\subsection{The marking monoid}
Introduce one variable $z_{d,+}$ and one variable $z_{d,-}$ for each
$d\in\mathcal S$. Let $I=\mathcal S\times\{+,-\}$.
A \emph{multi-index} is a function $\alpha:I\to\N$ whose
\emph{support} $\supp\alpha=\{i\in I:\alpha_i\ne0\}$ is finite.
Its total degree is $|\alpha|=\sum_{i\in I}\alpha_i$,
and its monomial is $z^\alpha=\prod_{i\in I}z_i^{\alpha_i}$.
The multi-index $e_i$ has value $1$ at $i$ and zero elsewhere.
The multi-indices form a commutative monoid under coordinatewise
addition, meaning an associative addition with identity $0$.

For a multi-index define its rate by
\begin{equation}\label{eq:marked-rate}
 \lambda(\alpha)
   =a\sum_{d\in\mathcal S}\alpha_{d,+}d\sqrt d
       +\overline a\sum_{d\in\mathcal S}\alpha_{d,-}d\sqrt d.
\end{equation}
Both sums are finite. Give the positive wave at $n=dk^2$ the mark
$z_{d,+}^{k^3}$, and its conjugate the mark $z_{d,-}^{k^3}$.
Equation~\eqref{eq:squarefree} says that its actual rate equals
the rate of its mark. Rates add when marks multiply.

\begin{lemma}\label{lem:rate-injective}
The map $\alpha\mapsto\lambda(\alpha)$ is injective. Thus two
products of signed waves have equal complex rates if and only if
their marking monomials are equal.
\end{lemma}

\begin{proof}
Write the two real totals in~\eqref{eq:marked-rate} as $U$ and $V$.
Since $a=\rho(1-i)$ with $\rho>0$,
\[
 \Rea\lambda=\rho(U+V),\qquad
 \Ima\lambda=\rho(V-U).
\]
Equality of complex rates therefore gives equality of $U$ and of
$V$ separately. Lemma~\ref{lem:radicals} identifies every rational
coefficient in each total, hence every coordinate of $\alpha$.
The converse follows at once from~\eqref{eq:marked-rate}.
\end{proof}

For example, the mode $4d$ has rate $8c_d$ and mark $z_{d,+}^8$,
the same mark as eight copies of the fundamental mode $d$.
This real collision is retained. Distinct squarefree parts supply
the independent directions; distinct mode indices need not do so.

\subsection{Formal series in the marks}
Let $\mathcal R[[z_i:i\in I]]$ be the ring of coefficient assignments
$F=\sum_\alpha f_\alpha z^\alpha$, with $f_\alpha\in\mathcal R$, and
write $[z^\alpha]F=f_\alpha$. No convergence in the variables $z_i$
is required. Multiplication is defined by
\[
 [z^\alpha](FG)=\sum_{\beta+\gamma=\alpha}f_\beta g_\gamma.
\]
This sum is finite, with
$\prod_{i\in\supp\alpha}(\alpha_i+1)$ possible choices of $\beta$.
The coefficient $[z^0]F$ is the constant coefficient.
For each $i\in I$ formal differentiation is defined by
\[
 [z^\alpha]\frac{\partial F}{\partial z_i}
          =(\alpha_i+1)f_{\alpha+e_i}.
\]
Finite coefficient sums prove the product rule and the chain rule
for substitution into a polynomial.

Define the marked $j$th derivative, for $j\ge0$, by
\begin{equation}\label{eq:marked-jets}
 F_j=[B^{(j)}]+\sum_{\substack{d\in\mathcal S\,,\ k\ge1}}
       \left([A_{j,dk^2}]z_{d,+}^{k^3}
            +[\overline{A_{j,dk^2}}]z_{d,-}^{k^3}\right).
\end{equation}
This is a well-defined formal series: a specified nonconstant
monomial receives at most one term in this display.

\begin{proposition}\label{prop:marked-identity}
Let $J\ge1$ and $P\in\C[X_0,\ldots,X_{J-1}]$. If $P(Y,Y',\ldots,Y^{(J-1)})=0$ on a tail, then
\[
 P(F_0,\ldots,F_{J-1})=0
              \quad\text{in }\mathcal R[[z_i:i\in I]].
\]
\end{proposition}

\begin{proof}
Fix a multi-index $\alpha$. Expanding the polynomial formally
collects exactly those labeled products whose marks multiply to
$z^\alpha$. By Lemma~\ref{lem:rate-injective}, these are exactly
the products of complex rate $\lambda(\alpha)$ in the analytic
expansion~\eqref{eq:ungrouped}. Both collections are finite by
Lemma~\ref{lem:common-budget}. Consequently
\[
 [z^\alpha]P(F_0,\ldots,F_{J-1})=[C_{\lambda(\alpha)}],
\]
where an absent rate means coefficient zero. Proposition~\ref{prop:separation}
sets this germ equal to zero. This holds for every $\alpha$, proving
the formal identity.
\end{proof}

\section{The Vandermonde Jacobian}
\label{sec:jacobian}

Only finitely many marking variables are needed for a fixed finite
family of derivatives. We choose them at distinct primes. The linear
coefficients form an invertible matrix over the germ ring, and this
forces every polynomial relation to have vanishing partial derivatives.

Fix $J\ge1$ and distinct primes $\ell_1,\ldots,\ell_J$.
For $1\le i\le J$ and $0\le j<J$ define
\[
 M_{ij}(p)=A_{j,\ell_i}(p).
\]
Since each prime is squarefree, equation~\eqref{eq:marked-jets} gives
$[z_{\ell_i,+}]F_j=[M_{ij}]$. The exponent of this mark is $1$,
so only the fundamental mode $n=\ell_i$ contributes.

\begin{lemma}\label{lem:vandermonde}
The determinant of the matrix $([M_{ij}])$ is a unit in $\mathcal R$.
\end{lemma}

\begin{proof}
By~\eqref{eq:amplitude-leading},
\[
 p^{-1/2}M_{ij}(p)\longrightarrow
        \kappa\ell_i^{-1/4}(-c_{\ell_i})^j.
\]
The determinant of the limiting matrix is
\begin{equation}\label{eq:vandermonde-limit}
 \left(\prod_{i=1}^J\kappa\ell_i^{-1/4}\right)
       \prod_{1\le i<k\le J}
          \bigl((-c_{\ell_k})-(-c_{\ell_i})\bigr),
\end{equation}
by the Vandermonde determinant formula. Indeed, the determinant of
$(x_i^j)$ is alternating in the $x_i$, vanishes whenever two of them
coincide, and has total degree $J(J-1)/2$. It is therefore a constant
multiple of $\prod_{i<k}(x_k-x_i)$; the coefficient of
$x_1^0x_2^1\cdots x_J^{J-1}$ is $1$ on both sides.
Every factor is nonzero: $\kappa\ne0$ and the numbers
$c_{\ell_i}=a\ell_i^{3/2}$ are distinct.
Continuity of the determinant therefore gives a nonzero limit of
$p^{-J/2}\det M(p)$. Thus $\det M(p)\ne0$ for every sufficiently
large $p$. Its reciprocal on that tail represents its inverse
in $\mathcal R$.
\end{proof}

The \emph{Jacobian matrix} for these choices is the $J\times J$
matrix of formal partial derivatives
\[
 \mathcal J_{ij}=\frac{\partial F_j}{\partial z_{\ell_i,+}},
       \qquad 1\le i\le J,\quad0\le j<J.
\]
Its entries lie in $\mathcal R[[z_i:i\in I]]$ and its constant
coefficient matrix is $([M_{ij}])$.

\begin{lemma}\label{lem:unit-series}
A formal series in $\mathcal R[[z_i:i\in I]]$ with unit constant
coefficient is a unit. Consequently the matrix $\mathcal J$ is
invertible over this ring.
\end{lemma}

\begin{proof}
For $F=f_0+\sum_{\alpha\ne0}f_\alpha z^\alpha$ with $f_0$ a unit,
construct $G$ recursively by $g_0=f_0^{-1}$ and
\[
 g_\alpha=-f_0^{-1}
   \sum_{\substack{\beta+\gamma=\alpha\,,\ \beta\ne0}}
                  f_\beta g_\gamma\qquad(\alpha\ne0).
\]
The sums are finite and $|\gamma|<|\alpha|$, so induction on total
degree defines every coefficient and gives $FG=1$.
The constant coefficient of $\det\mathcal J$ is $\det([M_{ij}])$,
a unit by Lemma~\ref{lem:vandermonde}. Hence $\det\mathcal J$ is a
unit, and the adjugate formula gives an inverse for $\mathcal J$.
This argument is valid over a ring with zero divisors.
\end{proof}

\begin{proposition}\label{prop:marked-independence}
For every $J\ge1$, the marked series $F_0,\ldots,F_{J-1}$ are
algebraically independent over $\C$.
\end{proposition}

\begin{proof}
If a nonzero relation existed, choose one of least total degree,
$P(F_0,\ldots,F_{J-1})=0$. Differentiate with respect to the $J$
chosen marking variables. Writing $P_{X_j}=\partial P/\partial X_j$,
the chain rule gives
\[
 \mathcal J\begin{pmatrix}
  P_{X_0}(F_0,\ldots,F_{J-1})\\
  \vdots\\
  P_{X_{J-1}}(F_0,\ldots,F_{J-1})
 \end{pmatrix}=0.
\]
Lemma~\ref{lem:unit-series} implies that all entries of this vector
vanish. A nonzero partial derivative $P_{X_j}$ would have smaller
total degree than $P$, contradicting the choice of $P$.
Thus all partial derivatives vanish as polynomials. In characteristic
zero this makes $P$ constant: any nonconstant monomial has a positive
exponent in some variable and contributes a nonzero derivative there.
A nonzero complex constant remains nonzero in $\mathcal R$ and in
the formal series ring, giving the final contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:physical}]
A polynomial identity among the derivatives of $Y$ gives, by
Proposition~\ref{prop:marked-identity}, the same polynomial identity
on their marked series. Proposition~\ref{prop:marked-independence}
then says that its polynomial is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A nonzero formal relation among $q,H,H',\ldots$ would give a nonzero
autonomous relation on $Y$ by Proposition~\ref{prop:transfer}.
Theorem~\ref{thm:physical} excludes it.
Clearing denominators then excludes every algebraic differential
equation over $\C(q)$.
\end{proof}

\begin{remark}[Why the square series behaves differently]
In Gaussian Poisson summation for the square-exponent theta series,
the dual rates are proportional to the integers $n^2$.
They therefore do not provide the infinitely many independent
squarefree directions used in~\eqref{eq:marked-rate}.
For example, a mode with rate $4$ and four copies of a mode with
rate $1$ have the same rate. Assigning an independent variable to
every mode would destroy that equality. The cubic marking preserves
its own collisions while retaining infinitely many independent
directions. Thus the argument is consistent with Jacobi's
differential equation for the square series.
\end{remark}

\section{Generating functions for sums of cubes}
\label{sec:corollary}

For an integer $k\ge1$, let $r_k(m)$ be the number of ordered tuples
$(n_1,\ldots,n_k)\in\N^k$ satisfying
$n_1^3+\cdots+n_k^3=m$. The Cauchy product gives
\[
 G_k(q):=\sum_{m\ge0}r_k(m)q^m=H(q)^k.
\]

\begin{corollary}\label{cor:sums-cubes}
For every $k\ge1$, the generating function $G_k$ is differentially
transcendental over $\C(q)$.
\end{corollary}

\begin{proof}
We use only elementary facts about differential fields. A subfield
of $\C((q))$ is a \emph{differential field} if it is closed under
$\partial_q$. The \emph{transcendence degree} of a field extension
is the largest size of an algebraically independent subset, or the
corresponding cardinal when that size is infinite. A field generated
by finitely many elements has finite transcendence degree, and
adjoining an algebraic element does not change it. See~\cite{Ritt}
for general differential-algebraic background.

Suppose $G=H^k$ is differentially algebraic. Choose a nonzero relation
$Q(G,G',\ldots,G^{(r)})=0$ over $\C(q)$ of least total degree, with
the highest variable actually occurring. Its partial derivative in
that variable does not vanish on the derivatives of $G$, by the
same minimal-degree argument used in Proposition~\ref{prop:transfer}.
Differentiating $Q=0$, including its rational-function coefficients,
expresses $G^{(r+1)}$ as a rational function of
$q,G,\ldots,G^{(r)}$. Hence
\[
 E=\C(q)(G,G',\ldots,G^{(r)})
\]
is a differential field of finite transcendence degree over $\C(q)$.
The field $E(H)$ is algebraic over $E$, since $H$ satisfies
$T^k-G=0$. It is also closed under differentiation: $H\ne0$ and
\[
 H'=\frac{G'}{kH^{k-1}}\in E(H),
\]
so the product and quotient rules differentiate every rational
expression in $H$ with coefficients in $E$ inside the same field.
All derivatives of $H$ therefore lie in this field of finite
transcendence degree. They are algebraically dependent over $\C(q)$,
contradicting Theorem~\ref{thm:main}.
\end{proof}

\section{Quartic polynomial values and periodic restrictions}
\label{sec:quartic}

We now extend the same proof to characteristic generating functions
of quartic polynomial values. The new analytic step is an exact
quartic contour formula, including the lower-degree terms of the
polynomial. The separation theorem of \S\ref{sec:separation} and the
Vandermonde argument of \S\ref{sec:jacobian} then apply with cube-free
indices.

\subsection{Normalization and the statement to be proved}
Retain the polynomial $P$, modulus $M$, residue set $R$, and value set
$S_{P,R}$ of Theorem~\ref{thm:quartic}. Write
\[
 P(x)=Ax^4+Bx^3+Cx^2+Dx+E,\qquad A>0,
 \qquad a=B/A,\quad b=C/A,\quad c=D/A.
\]
In particular, $E=P(0)\in\Z$. The coefficients $a,b,c$ are fixed
real numbers. Put
\[
 Q(x)=x^4+ax^3+bx^2+cx,\qquad
 T(q)=\sum_{\substack{n\ge0\\ n\bmod M\in R}}q^{P(n)-E},
 \qquad q(p)=e^{-1/(Ap^3)}.
\]
Here $T$ is a formal Laurent series: only finitely many of its
exponents can be negative. Since $P$ is eventually positive and
strictly increasing, and eventually exceeds all its values at the
remaining finitely many indices,
\begin{equation}\label{eq:quartic-finite-correction}
 F_{S_{P,R}}(q)-q^E T(q)
 \quad\hbox{is a Laurent polynomial.}
\end{equation}
In particular, replacing multiplicities by characteristic
coefficients affects only finitely many terms.

Adding a rational function, or multiplying by a nonzero rational
function, preserves differential algebraicity in both directions.
For example, substituting the derivatives of $g(q)X_0+h(q)$ into a
differential polynomial is an invertible triangular substitution
over $\C(q)$ when $g\ne0$. It therefore preserves nonzero relations.
It suffices to prove that $T$ is differentially transcendental.

The analytic function to be studied is
\begin{equation}\label{eq:quartic-Y}
 Y(p)=T(q(p))=
 \sum_{\substack{n\ge0\\ n\bmod M\in R}}e^{-Q(n)/p^3},
 \qquad p>0.
\end{equation}
This sum and all its derivatives converge normally locally in $p$.
Indeed, the positive quartic leading term dominates every
lower-degree term, uniformly on a sufficiently small complex
neighborhood of any fixed positive $p$.
We will prove that $Y,Y',Y'',\ldots$ are algebraically independent
over $\C$.

\subsection{Four classes of Laplace amplitudes}
We use the same admissible kernels and normalized Laplace transform
as in \S\ref{sec:laplace-algebra}. For
$\epsilon\in\{0,\tfrac14,\tfrac12,\tfrac34\}$, define
$\mathcal A_\epsilon$ by \eqref{eq:amplitude-class}, and put
\[
 \mathcal A^{(4)}
 =\mathcal A_0+\mathcal A_{1/4}
       +\mathcal A_{1/2}+\mathcal A_{3/4}.
\]
The superscript distinguishes this algebra from the two-class
algebra used for cubes. For a kernel $F$, write
$\mathcal I F(u)=\int_0^uF(v)\dd v$ and $\mathcal I^0F=F$.
Thus $\mathcal I F=F*1$, and
$\Lap(\mathcal I^hF)=p^{-h}\Lap F$ for every integer $h\ge0$.

\begin{lemma}\label{lem:quarter-algebra}
The set $\mathcal A^{(4)}$ is a $\C$-algebra, is closed under
differentiation, and contains the original amplitude algebra
$\mathcal A$. Every nonzero member has the form
$p^s(\gamma+o(1))$, where $s\in\tfrac14\Z$ and $\gamma\ne0$.
If $G$ is holomorphic near zero and $s\in\tfrac14\Z$, then
$p^sG(p^{-1})$ belongs to $\mathcal A^{(4)}$ as a germ.
\end{lemma}

\begin{proof}
The convolution argument in Proposition~\ref{prop:amplitude-algebra}
aligns integer outside powers within each class and multiplies the
four classes by adding their fractional parts modulo $1$.
Watson's lemma gives a first nonzero power within each nonzero
class. These four possible fractional parts are distinct, so the
largest leading power in a nonzero sum cannot cancel.
Differentiation preserves each class because
\[
 \frac{d}{dp}\bigl(p^s\Lap F(p)\bigr)
 =(s+1)p^{s-1}\Lap F(p)-p^s\Lap(uF(u))(p).
\]
Both kernels on the right are admissible.

For the last assertion write $G(z)=\sum_{h\ge0}g_hz^h$.
A Cauchy estimate gives $|g_h|\le C_0R_0^{-h}$ for some
$C_0,R_0>0$. The entire kernel
$\widehat G(u)=\sum_{h\ge0}g_hu^h/h!$ satisfies
$|\widehat G(u)|\le C_0e^{u/R_0}$ on the positive ray.
Termwise integration for $p>R_0^{-1}$ gives
$\Lap\widehat G(p)=G(p^{-1})$.
\end{proof}

Define the zero Fourier integral by
\[
 Z(p)=\int_0^\infty e^{-Q(x)/p^3}\dd x.
\]
Its membership in the amplitude algebra must be checked, since it
will occur in products with the nonzero modes.

\begin{lemma}\label{lem:quartic-zero}
The germs of $Z$ and all its derivatives belong to
$\mathcal A^{(4)}$, and
$Z^{(j)}(p)=O(p^{3/4-j})$ for each fixed $j\ge0$.
\end{lemma}

\begin{proof}
The function
\[
 \Phi(v)=\int_0^\infty
 e^{-z^4-avz^3-bv^2z^2-cv^3z}\dd z
\]
is entire in $v$. On $|v|\le R_0$, its integrand and each fixed
$v$-derivative are bounded by an integrable polynomial multiple of
$e^{-z^4+|a|R_0z^3+|b|R_0^2z^2+|c|R_0^3z}$.
This justifies holomorphic differentiation under the integral.
Write $\Phi(v)=\sum_{h\ge0}\phi_hv^h$, and for $r=0,1,2,3$ put
$\Phi_r(w)=\sum_{h\ge0}\phi_{4h+r}w^h$. Each $\Phi_r$ is entire,
by Cauchy estimates for $\Phi$.
The substitution $x=p^{3/4}z$ gives the exact identity
\begin{equation}\label{eq:quartic-zero-classes}
 Z(p)=p^{3/4}\Phi(p^{-3/4})
     =\sum_{r=0}^3p^{(3-3r)/4}\Phi_r(p^{-3}).
\end{equation}
Apply Lemma~\ref{lem:quarter-algebra} to
$G_r(w)=\Phi_r(w^3)$, and then differentiate.
The convergent expansion at $p^{-3/4}=0$ also gives the stated
growth estimates.
\end{proof}

\subsection{An exact quartic saddle contour}
For a positive Fourier frequency $\lambda$, define
\[
 f_\lambda(y)=y^4-i\lambda y,\qquad
 r_\lambda=(\lambda/4)^{1/3},\qquad
 s_\lambda=r_\lambda e^{i\pi/6},\qquad
 \chi_\lambda=f_\lambda(s_\lambda)
             =3r_\lambda^4e^{-i\pi/3}.
\]
A \emph{critical point} of $f_\lambda$ is a zero of its derivative;
its image is a \emph{critical value}. The three critical values here
are $\chi_\lambda$, $\overline{\chi_\lambda}$, and
$-3r_\lambda^4$.
The ray $\chi_\lambda+[0,\infty)$ therefore contains no other
critical value.

\begin{lemma}\label{lem:quartic-contour}
There are two branches $y_{\lambda,+}(u),y_{\lambda,-}(u)$,
$u>0$, satisfying
\[
 f_\lambda(y_{\lambda,\pm}(u))=\chi_\lambda+u,\qquad
 y_{\lambda,\pm}(u)=s_\lambda
       \pm\frac{1}{\sqrt6\,s_\lambda}\sqrt u+O(u).
\]
They lie in the open first quadrant. As $u\to\infty$, the plus
branch tends to infinity in the positive real direction and the
minus branch in the positive imaginary direction.
For an absolute constant $C_0$, they satisfy
\begin{equation}\label{eq:quartic-root-bounds}
 |y_{\lambda,\pm}(u)|\le C_0(r_\lambda+u^{1/4}),
 \qquad
 \sqrt u\,|y_{\lambda,\pm}'(u)|\le C_0r_\lambda^{-1}.
\end{equation}
The contour from $+i\infty$ along the minus branch to $s_\lambda$
and then along the plus branch to $+\infty$ may replace the broken
path $+i\infty\to0\to+\infty$ in the integral
\[
 \int e^{-p f_\lambda(y)}
             e^{-ay^3-by^2/p-cy/p^2}\dd y,\qquad p>0.
\]
\end{lemma}

\begin{proof}
The local expansion follows from
$f_\lambda''(s_\lambda)=12s_\lambda^2\ne0$ and the analytic
inverse function theorem after taking a square-root coordinate.
The branches continue along $u>0$: they meet no critical point
there, and a root of a polynomial with bounded coefficients cannot
escape to infinity while $u$ stays bounded.

Scaling $y=r_\lambda z$ reduces the geometric assertions to
$\lambda=4$. In this normalization
$s=e^{i\pi/6}$ and $\chi=3e^{-i\pi/3}$.
On the imaginary axis $f_4$ is real, whereas
$\Ima\chi=-3\sqrt3/2$.
On the positive real axis, the equation
$\Ima f_4(x)=\Ima\chi$ forces $x=3\sqrt3/8$; there
$\Rea f_4(x)=729/4096<3/2=\Rea\chi$.
Thus neither branch can leave the first quadrant for $u>0$.

The saddle ray separates the two branches. Indeed,
\[
 \Ima f_4(te^{i\pi/6})=\frac{\sqrt3}{2}(t^4-4t)
 \qquad(t\ge0)
\]
has its unique minimum at $t=1$, with value $\Ima\chi$.
The lifted level curve cannot cross this ray away from the saddle.
The initial plus branch lies below it and the minus branch above it.
For large $u$, the four roots are asymptotic to the four fourth roots
of $u$. Consequently the plus and minus branches approach the
positive real and positive imaginary directions, respectively.
Their derivatives equal $(4y^3-i\lambda)^{-1}$.
The local expansion, the large-$u$ root asymptotics, and compactness
of the intervening portion give \eqref{eq:quartic-root-bounds}
when $\lambda=4$. Scaling proves the general bounds.

For the contour deformation, truncate each branch at modulus $L$
and join its endpoint to $L$ or $iL$ by a short circular arc.
For all large $L$, these arcs lie in sectors where
$\Rea f_\lambda(y)\ge L^4/2-\lambda L$.
The modulus of the integrand is at most
\[
 \exp\{-p(L^4/2-\lambda L)+|a|L^3+|b|L^2/p+|c|L/p^2\}.
\]
Its product with the arc length tends to zero for each fixed $p>0$.
The integrand is entire, so Cauchy's theorem on the truncated
contours proves the assertion upon taking the limit.
\end{proof}

Define
\[
 J_p(i\lambda)=\int_0^\infty e^{-Q(x)/p^3+i\lambda x}\dd x,
 \qquad
 V_\lambda(p)=p\int_0^\infty e^{-p(y^4+\lambda y)}
                  e^{iay^3+by^2/p-icy/p^2}\dd y.
\]
The substitution $x=py$ followed by the contour deformation gives
the exact identity
\begin{equation}\label{eq:quartic-single-mode}
 J_p(i\lambda)=iV_\lambda(p)+W_\lambda(p),
\end{equation}
where the saddle contribution is
\begin{align}
 W_\lambda(p)=p e^{-\chi_\lambda p}
 \int_0^\infty e^{-pu}\bigl\{&
 y_{\lambda,+}'(u)e^{-ay_{\lambda,+}(u)^3
                  -by_{\lambda,+}(u)^2/p-cy_{\lambda,+}(u)/p^2}
 \notag\\[-2pt]
 &-
 y_{\lambda,-}'(u)e^{-ay_{\lambda,-}(u)^3
                  -by_{\lambda,-}(u)^2/p-cy_{\lambda,-}(u)/p^2}
 \bigr\}\dd u. \label{eq:quartic-saddle-integral}
\end{align}
All these integrals converge absolutely.
In particular, \eqref{eq:quartic-single-mode} is an exact replacement
for the Airy identity, with no omitted exponentially small remainder.

\subsection{The quartic wave kernels}
For integers $j,k\ge0$ put
\begin{align*}
 D_{\lambda,j,k}(u)=\sqrt u\bigl\{&
 y_{\lambda,+}'(u)y_{\lambda,+}(u)^{2j+k}
                       e^{-ay_{\lambda,+}(u)^3}\\
 &-y_{\lambda,-}'(u)y_{\lambda,-}(u)^{2j+k}
                       e^{-ay_{\lambda,-}(u)^3}\bigr\},\\
 E_{\lambda,j,k}(v)&=\frac1\pi\int_0^1
       \frac{D_{\lambda,j,k}(tv)}{\sqrt{t(1-t)}}\dd t.
\end{align*}
The first expression has a removable singularity at zero.
To see this, write $y_{\lambda,\pm}(u)=U_\lambda(\pm\sqrt u)$
locally and let $g(z)=z^{2j+k}e^{-az^3}$.
Then $D_{\lambda,j,k}(u)$ is
\[
 \frac12\{g(U_\lambda(w))U_\lambda'(w)
          +g(U_\lambda(-w))U_\lambda'(-w)\},\qquad w=\sqrt u.
\]
This is an even holomorphic function of $w$, hence holomorphic in $u$.
Continuation of the inverse branches gives a common holomorphic
neighborhood of the positive ray for all these kernels. Restricting
to a star-shaped subneighborhood permits the beta integral and all
primitives below to be taken on straight segments.

\begin{lemma}\label{lem:quartic-wave-kernel}
The series
\begin{equation}\label{eq:quartic-wave-kernel}
 K_\lambda
 =\sum_{j,k\ge0}\frac{(-b)^j(-c)^k}{j!\,k!}
                     \mathcal I^{j+2k}E_{\lambda,j,k}
\end{equation}
defines an admissible kernel. For every $p>0$,
\begin{equation}\label{eq:quartic-wave-laplace}
 W_\lambda(p)=\sqrt\pi\,p^{1/2}e^{-\chi_\lambda p}
                           \Lap K_\lambda(p),
 \qquad
 K_\lambda(0)=\frac{e^{-ia\lambda/4}}{\sqrt6\,s_\lambda}\ne0.
\end{equation}
For each fixed integer $h\ge0$, there is a constant $C_h$, depending
on $a,b,c,h$, such that
\begin{equation}\label{eq:quartic-kernel-moments}
 \int_0^\infty e^{-pu}u^h|K_\lambda(u)|\dd u
 \le C_h r_\lambda^{-1}
    e^{C_h(r_\lambda^3+r_\lambda^2+r_\lambda+1)}p^{-h-1}
 \qquad(p\ge1).
\end{equation}
\end{lemma}

\begin{proof}
Write $r=r_\lambda$ temporarily.
The root bounds \eqref{eq:quartic-root-bounds} give
\[
 |E_{\lambda,j,k}(u)|
 \le C_0r^{-1}e^{C_0|a|(r^3+u^{3/4})}
               [C_0(r+u^{1/4})]^{2j+k}.
\]
An $N$-fold primitive is bounded by the maximum of this expression
on $[0,u]$ times $u^N/N!$. Set
$X=C_1|b|u(r+u^{1/4})^2$ and
$V=C_1|c|u^2(r+u^{1/4})$, with a sufficiently large absolute $C_1$.
Since $(j+2k)!\ge j!(2k)!\ge j!(k!)^2$,
\[
 \sum_{j,k\ge0}\frac{X^jV^k}{j!\,k!\,(j+2k)!}
 \le
 \left(\sum_{j\ge0}\frac{X^j}{(j!)^2}\right)
 \left(\sum_{k\ge0}\frac{V^k}{(k!)^3}\right)
 \le e^{2\sqrt X+3V^{1/3}}.
\]
The last inequality follows by taking diagonal subseries in
products of two or three exponential series.
Thus, with constants depending only on $a,b,c$,
\begin{equation}\label{eq:quartic-kernel-growth}
 |K_\lambda(u)|\le C_2r^{-1}
 \exp\{C_2r^3+C_2r\sqrt u
                 +C_2r^{1/3}u^{2/3}+C_2u^{3/4}\}.
\end{equation}
For fixed $\lambda$ this grows more slowly than $e^{\delta u}$ for
every $\delta>0$, up to a constant factor.
On a compact subset of the common star-shaped complex neighborhood,
the inverse branches and their regularized derivatives have uniform
bounds. The same factorial majorant proves normal convergence of
\eqref{eq:quartic-wave-kernel}. This proves admissibility.

The beta--gamma identity with parameters $(1/2,1/2)$ gives, for
each of the kernels in the definition,
\[
 p\int_0^\infty e^{-pu}u^{-1/2}D_{\lambda,j,k}(u)\dd u
       =\sqrt\pi\,p^{1/2}\Lap E_{\lambda,j,k}(p).
\]
For example, apply the substitutions $x=vt$, $y=v(1-t)$ to
\[
 \frac1\pi\int_0^\infty e^{-v}\int_0^1
 \frac{D_{\lambda,j,k}(vt/p)}{\sqrt{t(1-t)}}\dd t\,\dd v.
\]
Using $\Lap(\mathcal I^N E)=p^{-N}\Lap E$ and expanding the
two exponentials containing $p^{-1}$ and $p^{-2}$ in
\eqref{eq:quartic-saddle-integral} proves
\eqref{eq:quartic-wave-laplace}.
All interchanges are absolute: in the saddle integral a majorant is
a constant multiple of
\[
 e^{-pu}u^{-1/2}
 \exp\{C_3|a|(r^3+u^{3/4})
       +C_3|b|(r^2+\sqrt u)/p
       +C_3|c|(r+u^{1/4})/p^2\},
\]
which is integrable for every $p>0$; the kernel side is controlled
by \eqref{eq:quartic-kernel-growth}.
At zero, every positive-order primitive vanishes. Hence
$K_\lambda(0)=e^{-as_\lambda^3}/(\sqrt6s_\lambda)$, and
$s_\lambda^3=i\lambda/4$ proves the stated value.

Finally, each of $C_2r\sqrt u$, $C_2r^{1/3}u^{2/3}$ and
$C_2u^{3/4}$ is at most $u/6$ plus, respectively, a constant
multiple of $r^2$, $r$, or $1$.
Thus \eqref{eq:quartic-kernel-growth} is at most
$C_4r^{-1}e^{C_4(r^3+r^2+r+1)}e^{u/2}$.
For $p\ge1$, use $p-\tfrac12\ge p/2$ and
$\int_0^\infty e^{-(p/2)u}u^h\dd u=h!(2/p)^{h+1}$.
This proves \eqref{eq:quartic-kernel-moments}.
\end{proof}

For later use, put
\[
 \lambda_m=2\pi m/M,\qquad
 \alpha_M=3\left(\frac{\pi}{2M}\right)^{4/3}e^{-i\pi/3},
 \qquad \chi_m=\chi_{\lambda_m}=\alpha_M m^{4/3}
 \qquad(m\ge1).
\]
Define $A_{j,m}(p)$ by
$W_{\lambda_m}^{(j)}(p)=e^{-\chi_m p}A_{j,m}(p)$.

\begin{corollary}\label{cor:quartic-wave-jets}
The germs of $A_{j,m}$ and their conjugates lie in
$\mathcal A_{1/2}$. With constants allowed to depend on the fixed
coefficients $a,b,c$ and modulus $M$, for every fixed $j$ one has
\begin{align}
 |A_{j,m}(p)|&\le C_jp^{1/2}
                m^{4j/3-1/3}e^{C_jm}
                    &&(m\ge1,\ p\ge1), \label{eq:quartic-wave-budget}\\
 p^{-1/2}A_{j,m}(p)&\longrightarrow
                 \eta_m(-\chi_m)^j,\qquad
 \eta_m=\frac{\sqrt\pi\,e^{-ia\lambda_m/4}}
                        {\sqrt6\,s_{\lambda_m}}\ne0 .
                   \label{eq:quartic-wave-leading}
\end{align}
The sums of the waves and of any fixed number of their derivatives
converge absolutely and uniformly on compact positive $p$-intervals.
\end{corollary}

\begin{proof}
Write
$W_{\lambda_m}=\sqrt\pi e^{-\chi_m p}p^{3/2}
\int_0^\infty e^{-pu}K_{\lambda_m}(u)\dd u$.
Leibniz's rule gives exactly the derivative formula of
Lemma~\ref{lem:derivative-amplitudes}, with the new kernel and rate.
The moments in \eqref{eq:quartic-kernel-moments} prove
\eqref{eq:quartic-wave-budget}, since $r_{\lambda_m}$ and
$|\chi_m|$ are fixed positive multiples of $m^{1/3}$ and
$m^{4/3}$, respectively. The smaller powers $m^{2/3}$ and $m^{1/3}$ in the
exponential bound can be absorbed into $C_jm$.
The kernel value at zero and Watson's lemma give
\eqref{eq:quartic-wave-leading}; every other derivative term loses
at least one power of $p$. Polynomial multiples of the kernels
are admissible, which proves the class assertion.
On any compact positive $p$-interval the same estimates give a
majorant of the form
$C m^N e^{C m-\rho m^{4/3}}$ with $\rho>0$.
It is summable and justifies termwise differentiation.
\end{proof}

\subsection{The rotated endpoint contribution}
The term $V_\lambda$ in \eqref{eq:quartic-single-mode} has an
analytic Laplace kernel as well. For $u\ge0$, let $v_\lambda(u)$
be the unique nonnegative solution of
$v^4+\lambda v=u$. The polynomial is strictly increasing on
the nonnegative ray, and
\[
 v_\lambda'(u)=\frac1{4v_\lambda(u)^3+\lambda},\qquad
 v_\lambda(u)\le\min(u/\lambda,u^{1/4}),\qquad
 v_\lambda'(u)\le\lambda^{-1}.
\]
The inverse function theorem extends $v_\lambda$ holomorphically
near that ray. Define
\begin{equation}\label{eq:quartic-endpoint-kernel}
 Q_\lambda(u)=\sum_{j,k\ge0}\frac{b^j(-ic)^k}{j!\,k!}
 \mathcal I^{j+2k}
 \bigl(e^{ia v_\lambda^3}v_\lambda^{2j+k}v_\lambda'\bigr)(u),
 \qquad L_\lambda(u)=Q_\lambda(u)-\lambda^{-1}.
\end{equation}

\begin{lemma}\label{lem:quartic-endpoint}
These series define admissible kernels and
$V_\lambda=\Lap Q_\lambda$ for every $p>0$.
With $D_0=2\sqrt{|b|}+3|c|^{1/3}$, one has
\begin{equation}\label{eq:quartic-endpoint-bound}
 |L_\lambda(u)|\le u^3\left[
 4\lambda^{-5}+|a|\lambda^{-4}
 +\bigl(|b|\lambda^{-3}+|c|\lambda^{-2}\bigr)e^{D_0u^{3/4}}
 \right]\qquad(u\ge0).
\end{equation}
On every fixed complex disk, for all sufficiently large $\lambda$,
$L_\lambda$ has a holomorphic extension satisfying
$L_\lambda=O(\lambda^{-2})$ uniformly on that disk.
\end{lemma}

\begin{proof}
On compact subsets of a star-shaped neighborhood of the ray, the
$(j,k)$ summand in \eqref{eq:quartic-endpoint-kernel} is bounded
by $C_0C_1^jC_2^k/(j!\,k!\,(j+2k)!)$.
This proves normal convergence.
On the positive ray $a$ is real and
$|e^{ia v^3}-1|\le|a|v^3$. The zeroth term minus $\lambda^{-1}$
is therefore bounded by
$u^3(4\lambda^{-5}+|a|\lambda^{-4})$.
For $j\ge1$, use
$v_\lambda^2v_\lambda'\le u^2\lambda^{-3}$
once, and $v_\lambda\le u^{1/4}$ for the remaining powers.
For $j=0,k\ge1$, use
$v_\lambda v_\lambda'\le u\lambda^{-2}$ once.
The respective primitive bounds are
\[
 \frac{\lambda^{-3}u^{3j/2+9k/4+3/2}}{(j+2k)!},
 \qquad
 \frac{\lambda^{-2}u^{9k/4+3/4}}{(2k)!}.
\]
After removing one factor $|b|u^3\lambda^{-3}$ or
$|c|u^3\lambda^{-2}$, sum by the factorial inequalities used in
Lemma~\ref{lem:quartic-wave-kernel}. This gives
\eqref{eq:quartic-endpoint-bound}.

Substitution $u=y^4+\lambda y$ in the integral for $V_\lambda$,
expansion of the two exponentials involving negative powers of $p$,
and $\Lap\mathcal I^h=p^{-h}\Lap$ give $V_\lambda=\Lap Q_\lambda$.
Before expansion an absolute majorant is
\[
 \lambda^{-1}
       e^{-pu+|b|u^{1/2}/p+|c|u^{1/4}/p^2},
\]
which is integrable for every $p>0$.
After expansion, \eqref{eq:quartic-endpoint-bound} supplies the
Laplace majorant. Thus the identities are exact.

For the complex uniform estimate, the scaling identity
$v_\lambda(z)=\lambda^{1/3}v_1(z/\lambda^{4/3})$
and the inverse function theorem at zero give
$v_\lambda(z)=O(z/\lambda)$ and
$v_\lambda'(z)=O(\lambda^{-1})$ on any prescribed disk, once
$\lambda$ is large enough. The zeroth summand minus
$\lambda^{-1}$ is $O(\lambda^{-4})$; the sum with $j\ge1$
is $O(\lambda^{-3})$; the terms with $j=0,k\ge1$ are
$O(\lambda^{-2})$. The compact factorial majorants justify these
estimates for the entire sums.
\end{proof}

\subsection{One-sided Poisson summation with periodic weights}
Define the bounded periodic Fourier coefficients and a boundary
constant by
\[
 \gamma_m=\sum_{r\in R}e^{-2\pi i mr/M},\qquad
 C_R=\sum_{r\in R}\left(\frac12-\frac rM\right).
\]
Then $|\gamma_m|\le |R|$,
$\gamma_{-m}=\overline{\gamma_m}$, and
$\gamma_{M\ell}=|R|$ for every integer $\ell$.

\begin{proposition}\label{prop:quartic-poisson}
There is an admissible kernel $K_R$ such that
\begin{equation}\label{eq:quartic-poisson}
 Y(p)=C_R+\frac{|R|}{M}Z(p)+\Lap K_R(p)
  +\frac1M\sum_{m\ge1}
       \left(\gamma_m W_{\lambda_m}(p)
              +\overline{\gamma_m W_{\lambda_m}(p)}\right).
\end{equation}
The displayed wave series is absolutely convergent and may be
differentiated any fixed number of times. In addition,
$(\Lap K_R)^{(j)}(p)=O(p^{-j-3})$ for $p\ge1$.
\end{proposition}

\begin{proof}
Periodize, with period $M$, the function which is $e^{-Q(x)/p^3}$
for $x>0$, zero for $x<0$, and $1/2$ at zero.
It is smooth away from the multiples of $M$, with one jump per
period, and has integrable derivatives on each smooth piece.
Its Fourier series converges to the midpoint of the one-sided
limits. Evaluating at the residues in $R$ gives
\[
 Y(p)=\frac{\mathbf1_{\{0\in R\}}}{2}
       +\frac{|R|}{M}Z(p)
       +\frac2M\sum_{m\ge1}\Rea\bigl(\gamma_mJ_p(i\lambda_m)\bigr).
\]
At this stage the sum means the limit of symmetric Fourier partial
sums. The term $i/\lambda_m$ from \eqref{eq:quartic-single-mode}
has the boundary contribution
\[
 \frac{\mathbf1_{\{0\in R\}}}{2}
  +\frac2M\sum_{m\ge1}\Rea(i\gamma_m/\lambda_m)=C_R.
\]
Indeed, for $0<r<M$,
$\sum_{m\ge1}\sin(2\pi mr/M)/m=\pi(1/2-r/M)$; at $r=0$
the sine series is zero. This familiar sawtooth Fourier identity
also follows by integrating the geometric series with radius
$0<t<1$ and taking its radial limit, or by the same midpoint
Fourier theorem.

After this subtraction put, on the real ray,
\[
 K_R(u)=\frac2M\sum_{m\ge1}
          \Rea\bigl(i\gamma_mL_{\lambda_m}(u)\bigr).
\]
For holomorphic extension take each real part by reflection,
as in \eqref{eq:reflected-kernel}.
The estimate \eqref{eq:quartic-endpoint-bound} and
$\sum_m\lambda_m^{-2}<\infty$ give
$|K_R(u)|\le C_0u^3e^{D_0u^{3/4}}$.
Lemma~\ref{lem:quartic-endpoint} proves normal convergence of the
tail on any fixed disk. The remaining finitely many summands
have local holomorphic extensions near every point of the ray.
Thus $K_R$ is admissible.
Its real-axis bound justifies summing the Laplace integrals
absolutely and gives \eqref{eq:quartic-poisson}.
Differentiating these integrals and substituting $v=pu$ gives
the bound $O(p^{-j-3})$, because
$e^{-v+D_0v^{3/4}}$ has every polynomial moment finite.
The wave assertions follow from
Corollary~\ref{cor:quartic-wave-jets}.
\end{proof}

\subsection{Separation and cube-free coordinates}
The background
$B_*(p)=C_R+(|R|/M)Z(p)+\Lap K_R(p)$ and all its derivatives
belong to $\mathcal A^{(4)}$ by
Lemmas~\ref{lem:quarter-algebra} and \ref{lem:quartic-zero}.
They are $O(p^{3/4})$ for $p\ge1$.
For a polynomial relation of total degree at most $D$ among $Y$
and finitely many of its derivatives, expansion of
\eqref{eq:quartic-poisson} and its derivatives therefore has the
same properties as Lemma~\ref{lem:common-budget}, with
$p^{3D/4}$ in place of $p^{D/2}$.
In detail, each selected wave has rate
$\alpha_Mm^{4/3}$ or $\overline{\alpha_M}m^{4/3}$, with positive
real part, and amplitude bounded by a polynomial in $m$ times
$p^{1/2}e^{C_0m}$. The weights are summable since
\[
 \sum_{m\ge1}m^N e^{C_0m-\rho m^{4/3}}<\infty
 \qquad(\rho>0).
\]
There are only finitely many labels below any real-rate ceiling,
as before. Every grouped coefficient lies in $\mathcal A^{(4)}$
and hence has a first nonzero power unless it vanishes as a germ.
The proof of Proposition~\ref{prop:separation}, including its
finite-frequency averaging and exponentially small tail estimate,
now applies verbatim. Every coefficient at a full complex rate
must vanish separately.

A positive integer is \emph{cube-free} if no prime cube divides it.
Let $\mathcal T$ be the set of positive cube-free integers.
Unique factorization gives
\[
 m=dk^3,\qquad d\in\mathcal T,\quad k\ge1,\qquad
 m^{4/3}=d^{4/3}k^4.
\]

\begin{lemma}\label{lem:cube-free-radicals}
The numbers $d^{1/3}$, $d\in\mathcal T$, are linearly independent
over $\Q$.
\end{lemma}

\begin{proof}
This is a special case of the classical independence theorem for
radicals; see \cite{Mordell}. We give the required argument.
Let $\zeta=e^{2\pi i/3}$ and $K=\Q(\zeta)$.
For distinct primes $\ell_1,\ldots,\ell_s$, put
$\theta_i=\ell_i^{1/3}>0$.
Inductively, $K(\theta_1,\ldots,\theta_r)$ has the basis
\[
 \prod_{i=1}^r\theta_i^{e_i},\qquad 0\le e_i<3,
\]
over $K$, and has automorphisms independently multiplying each
$\theta_i$ by $\zeta$ while fixing $K$.
Here an automorphism is an invertible field map; fixing $K$ means
that every element of $K$ is unchanged.

Suppose $\theta^3=\ell_{r+1}$ for an element $\theta$ of the field
already constructed. Under the $i$th automorphism, $\theta$ is
multiplied by some $\zeta^{t_i}$, because its cube is fixed.
Expand $\theta$ in the displayed basis. Comparing coefficients
under each automorphism shows that every nonzero basis coefficient
has $e_i=t_i$ for all $i$. Thus
$\theta=h\prod_i\theta_i^{e_i}$ with $h\in K$.
Cubing and multiplying the resulting identity by its complex
conjugate gives
\[
 \ell_{r+1}^2=(h\overline h)^3
                      \prod_{i=1}^r\ell_i^{2e_i}.
\]
But $h\overline h\in\Q$, so the exponent of $\ell_{r+1}$ on the
right is divisible by $3$, whereas it is $2$ on the left.
This contradicts unique prime factorization for rational numbers.
Hence $X^3-\ell_{r+1}$ has no root in the old field, so is
irreducible. Adjoining its positive root extends the basis.
Each old automorphism extends while fixing this root, and the new
automorphism fixes the old field and multiplies the root by $\zeta$;
these maps are well defined by the irreducible polynomial.
The induction follows, including the
prime $3$ without an exception.
Distinct cube-free radicals in any finite collection are distinct
basis monomials for a sufficiently large collection of primes.
They are therefore independent even over $K$, and in particular
over $\Q$.
\end{proof}

Give the positive wave at $m=dk^3$ the mark $z_{d,+}^{k^4}$
and its conjugate the mark $z_{d,-}^{k^4}$.
For a finite multi-index $\nu$ the corresponding rate is
\[
 \Lambda(\nu)=\alpha_M\sum_{d\in\mathcal T}\nu_{d,+}d^{4/3}
       +\overline{\alpha_M}\sum_{d\in\mathcal T}\nu_{d,-}d^{4/3}.
\]
This rate map is injective. Its real and imaginary parts determine
the two real sums separately, since both $\Rea\alpha_M$ and
$\Ima\alpha_M$ are nonzero. Lemma~\ref{lem:cube-free-radicals}
then identifies every rational coefficient in each sum.
Consequently the same coefficientwise argument as in
Proposition~\ref{prop:marked-identity} turns a polynomial
identity among the actual functions into an identity of the marked series
\[
 F_j=[B_*^{(j)}]
 +\frac1M\sum_{\substack{d\in\mathcal T\\ k\ge1}}
 \left(
 \gamma_{dk^3}[A_{j,dk^3}]z_{d,+}^{k^4}
 +\overline{\gamma_{dk^3}}\,[\overline{A_{j,dk^3}}]
                                     z_{d,-}^{k^4}\right).
\]
These series use the formal-series construction over the germ ring
$\mathcal R$ given in \S\ref{sec:marks}.

\subsection{Periodic zeros and the Vandermonde argument}
A cube-free direction $d$ is called \emph{active} if
$\gamma_{dk^3}\ne0$ for at least one $k\ge1$.
There are infinitely many such directions.
Indeed, write $M=uv^3$ with $u$ cube-free. For every prime
$\ell$ not dividing $M$, the integer $u\ell$ is cube-free and
$\gamma_{(u\ell)v^3}=\gamma_{M\ell}=|R|>0$.

Choose $J$ distinct active directions $d_1,\ldots,d_J$.
For each $i$, let $k_i$ be the least positive integer with
$\gamma_{d_i k_i^3}\ne0$, and set
$m_i=d_i k_i^3$, $h_i=k_i^4$.
Every entry in row $i$ of the marked Jacobian
$(\partial F_j/\partial z_{d_i,+})_{i,j}$ is divisible by
$z_{d_i,+}^{h_i-1}$.
After this common monomial is removed, the constant coefficient
matrix is
\[
 \left(\frac{h_i\gamma_{m_i}}{M}[A_{j,m_i}]\right)_{
                  1\le i\le J,\ 0\le j<J}.
\]
By \eqref{eq:quartic-wave-leading}, its determinant divided by
$p^{J/2}$ has the nonzero limit
\[
 \left(\prod_{i=1}^J\frac{h_i\gamma_{m_i}\eta_{m_i}}M\right)
 \prod_{1\le i<k\le J}\bigl((-\chi_{m_k})-(-\chi_{m_i})\bigr).
\]
The rates are distinct because the $m_i$ are distinct.
The divided Jacobian is therefore invertible over the formal-series
ring, by Lemma~\ref{lem:unit-series}.

Multiplication by any monomial is injective in that ring: it merely
shifts the coefficient indices. This remains true even though the
germ ring can have zero divisors.
Thus the original Jacobian has trivial kernel.
Differentiating a polynomial relation of least total degree with
respect to the $J$ selected marking variables now forces all its
partial derivatives to vanish, exactly as in
Proposition~\ref{prop:marked-independence}.
There is no nonzero relation. Rate separation then proves that
$Y,Y',\ldots,Y^{(J-1)}$ are algebraically independent over $\C$
for every $J$.

\begin{proof}[Proof of Theorem~\ref{thm:quartic}]
If $F_{S_{P,R}}$ were differentially algebraic, so would be $T$,
by \eqref{eq:quartic-finite-correction}.
The coefficients of $T$ are bounded by four, and $T$ has only
finitely many negative powers.
Thus the formal-to-analytic evaluation argument of
\S\ref{sec:transfer} applies to $T$ and its derivatives on
$0<|q|<1$.
The polynomial differential-system proof in that section also
applies, with
\[
 r=p^{-1},\qquad r'=-r^2,\qquad q'=(3/A)r^4q
\]
in place of the cubic change of variable.
Choose a least-degree relation on the actual functions, invert
its nonzero partial derivative with respect to the highest-index
variable locally, and differentiate
as in \eqref{eq:last-state}.
The resulting finite polynomial system contains
$Y=T(q(p))$ as a coordinate; no subtraction of the background
is needed. Lemma~\ref{lem:polynomial-system} gives a nonzero
autonomous relation on $Y$, and real-analytic continuation extends
it to the positive ray.
The marked argument just proved excludes this relation.
Theorem~\ref{thm:quartic-main} follows by taking $P(x)=x^4$,
$M=1$, and $R=\{0\}$.
\end{proof}

\subsection{Examples}
The theorem gives characteristic generating functions of quartic value sets. In particular, each of the following is
differentially transcendental:
\[
 \sum_{n\ge0}\, q^{n^4},\qquad
 \sum_{n\ge0}\, q^{(3n+1)^4},\qquad
 \sum_{\substack{n\ge1\\(n,M)=1}} q^{n^4}\quad(M\ge2),
 \qquad
 \sum_{n\ge0}\, q^{n^4+n^2}.
\]
The second and third examples are proper subsets of the fourth
powers. More generally, every nonempty union of input residue
classes is allowed, without a symmetry condition.
The polynomial need not be a translated or rescaled fourth power.
For example,
\[
 \sum_{n\ge0}\, q^{n^4+n^3+n^2+n}
 \qquad\hbox{and}\qquad
 1+\sum_{n\ge4}\, q^{\binom n4}
\]
are characteristic series covered by the theorem.
The sparse subset of squares $\{n^2(n+1)^2:n\ge0\}$ is another
example, by taking $P(x)=x^2(x+1)^2$.
For the binomial example $P(x)=x(x-1)(x-2)(x-3)/24$ is integer-valued,
the repeated value at $n=0,1,2,3$ is counted once, and its values
are strictly increasing for $n\ge3$.
Finite modifications of any of these sets preserve differential
transcendence, by the rational-translation argument above.
All these applications use the exact mode decomposition, Laplace
amplitude algebra, rate separation, and Vandermonde determinant
proved in this paper.

\section{Final remarks}
\label{sec:final-remarks}

\begingroup\small
\subsection{Asymptotics for sums of cubes}
\label{rem:representation-asymptotics}
Fix $k\ge8$ and let $e(u)=e^{2\pi i u}$. The \emph{singular series}
is
\[
 \Sigma_k(n)=\sum_{m\ge1}m^{-k}
 \sum_{\substack{1\le a\le m\\(a,m)=1}}
 \left(\sum_{x=1}^m e(ax^3/m)\right)^k e(-an/m).
\]
It converges absolutely and is bounded above and below by positive
constants depending on $k$; see~\cite[Ch.~4]{Vau97}.
The classical formula is
\begin{equation}\label{eq:representation-asymptotics}
 r_k(n)=\frac{\Gamma(4/3)^k}{\Gamma(k/3)}
       \Sigma_k(n)n^{k/3-1}+o(n^{k/3-1}).
\end{equation}
Hardy and Littlewood proved this for $k\ge9$, and Vaughan extended
it to $k=8$~\cite{Vau86}; see also~\cite[\S1]{BW10}.
Allowing zero coordinates changes only the lower-order term, by
the fourth- and eighth-moment estimates for cubic exponential
sums~\cite[Ch.~2]{Vau97}. Thus differential transcendence of the
generating function is compatible with precise asymptotics for
its coefficients.

\subsection{Prime-counting and prime-exponent series}
\label{rem:prime-exponents}
Let $\pi(x)$ be the number of primes at most $x$, for real $x\ge0$,
and put
\[
 I(q)=\sum_{p\ {\rm prime}}q^p,\qquad
 \Pi(q)=\sum_{n\ge0}\pi(n)q^n.
\]
Helminen~\cite{HelminenPrimes} proved that both series are
differentially transcendental over $\C(q)$, resolving the
prime-counting part of~\cite[Conj.~2.5]{Pak}.
Their differential transcendence is equivalent, since
\begin{equation}\label{eq:prime-counting-relation}
 (1-q)\Pi(q)=I(q),
\end{equation}
and multiplication by a nonzero rational function preserves
differential algebraicity in both directions by Leibniz's rule.
Define $\operatorname{li}(x)=\int_2^x du/\log u$ for $x\ge2$.
Helminen's argument combines a separate analytic criterion with
\[
 \pi(x)-\operatorname{li}(x)
   =O_M\!\left(\frac{x}{(\log x)^M}\right)
   \qquad(x\to\infty)
\]
for every $M\in\N$, where the implied constant may depend on $M$.
In the Lean formalization, this estimate is
proved from the quantitative prime number theorem of the
\emph{Prime Number Theorem and More} project (PNT+)~\cite{PNT}.
The cubic and quartic arguments above use different analytic
representations; their prime labels are Fourier indices.
If $p_n$ denotes the $n$-th prime, the series
$\sum_{n\ge1}p_nq^n$ is the other part of Conjecture~2.5 and is
not settled by the cited release.

\subsection{Automatic sets}
\label{rem:automatic-sets}
Fix an integer $b\ge2$. A set $S\subseteq\N$ is \emph{$b$-automatic}
if a finite automaton decides membership in $S$ by reading base-$b$
digits. It is \emph{ultimately periodic} if, apart from finitely many
integers, membership depends only on the residue modulo a fixed
positive integer. A linear \emph{Mahler equation} for
$F_S(t)=\sum_{n\in S}t^n$ is a relation
\[
 \sum_{j=0}^{r}a_j(t)F_S(t^{b^j})=0,
 \qquad a_j(t)\in\C(t),
\]
with coefficients not all zero. Automatic generating functions
satisfy such equations~\cite{DHR}.
Adamczewski, Dreyfus and Hardouin proved that a formal power-series
solution of such an equation is either rational or differentially
transcendental~\cite[Thm.~1.2, Case~M]{ADH}.
For a series with coefficients in $\{0,1\}$, rationality is equivalent
to ultimate periodicity: a constant-coefficient recurrence has only
finitely many states, and the converse follows by summing geometric
series. Thus an automatic characteristic series satisfies an
algebraic differential equation exactly when its set is ultimately
periodic. These results use Mahler equations, independently of the
method of this paper; earlier automatic examples appear in~\cite{DHR}.

\subsection{Higher degrees and the scope of the extension}
\label{rem:higher-powers}
Theorem~\ref{thm:quartic} shows that the method does extend beyond
cubes. It covers every integer-valued quartic with positive leading
coefficient and every nonempty periodic restriction on its inputs,
including proper subsets of the fourth powers. Its proof uses exact
Laplace representations throughout; the lower-degree polynomial
terms have not been discarded in a saddle-point approximation.

For $d\ge5$, write $H_d(q)=\sum_{n\ge0}q^{n^d}$.
With $q=e^{-p^{-(d-1)}}$ and $x=py$, the Fourier phase is
$p(-y^d+2\pi i m y)$, and its stationary values are proportional
to $m^{d/(d-1)}$. To extend the proof one must identify the
contributing contours, place every amplitude and endpoint term in
a common algebra with the first-nonzero-power property, and resolve
the additive relations among all contributing complex rates.
The two quartic rates and the cube-free marking proved in
\S\ref{sec:quartic} do not supply these steps in higher degree.
The asymptotic expansions in~\cite{Paris} alone are insufficient:
their remainders can contain precisely the exponentially small
terms that must be separated. No assertion for general degree
$d\ge5$, or for arbitrary nonperiodic subsets of the power values,
is made here.

\par\endgroup

\begingroup
\hypersetup{urlcolor=black}

\endgroup
\end{document}